\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,tabularx,placeins,needspace}
\usepackage{tikz}
\usetikzlibrary{patterns}

\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\usepackage{enumitem}
\setlist{topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\title{Every Planar Graph has an Integral Drawing}

\author{{Shiva Kintali}\footnote{Email: \texttt{shiva.kintali@gmail.com}\ \ \ \ \ Homepage: \href{https://shivakintali.github.io/}{\nolinkurl{shivakintali.github.io}}  }}

\date{December 17, 2026}

\definecolor{ink}{HTML}{17394F}
\definecolor{sea}{HTML}{006A60}
\definecolor{rust}{HTML}{99411F}
\tikzset{
 active region/.style={fill=MidnightBlue!9},
 receiver region/.style={fill=sea!13,
   postaction={pattern=dots,pattern color=ink!65}},
 finished region/.style={fill=rust!17,
   postaction={pattern=north east lines,pattern color=rust!65!ink}},
 reserved region/.style={fill=sea!15,
   postaction={pattern=north west lines,pattern color=ink!55}}
}
\NewDocumentCommand{\vertex}{o m m}{\fill[ink] (#2) circle (1.55pt)
 node[#3,ink,font=\small,fill=white,inner sep=1.15pt,outer sep=1.3pt]
 {$\IfNoValueTF{#1}{#2}{#1}$};}
\begin{document}
\maketitle

\begin{abstract}
Harborth conjecture states that every planar graph has a crossing-free straight-line drawing
in which every edge has an integer length. Kleber’s strengthening asks for the vertices themselves
to have integer coordinates. In this paper, we settle these conjectures in the affirmative.
\end{abstract}

\noindent {\bf Use of AI}: The author designed the high-level strategy and used Codex to write code, construct examples and configurations, prove several structural properties and impossibility results. Several GPT models including GPT 5.5, GPT 5.6 Sol, GPT 6 Astra, GPT 6.2 Astra, and GPT 6.3 Astra made progress and contributed several positive and negative results in the last 9 months. The author is solely responsible for the correctness of the proofs.

\section{Introduction}\label{sec:intro}

In a \emph{plane straight-line drawing}, the vertices of a finite
simple graph occupy distinct points in $\mathbb R^2$. Each edge is
the segment between its endpoints, and its open segment is disjoint
from all other edge segments and vertex positions. F\'ary's theorem
gives such a drawing for every simple planar graph~\cite{Fary}.
De Fraysseix, Pach, and Pollack and, independently, Schnyder showed that
an $n$-vertex planar graph can be drawn on an integer grid of width
and height $O(n)$~\cite{FPP,Schnyder}. An edge with displacement
$(a,b)\in\Z^2$ has integer length precisely when $a^2+b^2$ is a
perfect square.

Harborth and his coauthors studied integer-length drawings of the
Platonic graphs~\cite{HKMS}. Kemnitz and Harborth conjectured that
every simple planar graph has a plane straight-line drawing with
integer edge lengths~\cite{KH}. Kleber asked whether the vertex
coordinates can also be integers~\cite{Kleber}. We prove this stronger
statement by extending the approach developed in Part~I~\cite{PartI}.

\begin{theorem}[Main result]\label{th:main}
Every finite simple planar graph has a plane straight-line drawing
with vertices in $\Z^2$ and all edge lengths in $\Z$.
\end{theorem}

A segment is \emph{paid} if its endpoints lie in $\Q^2$ and its
length is rational. We first draw the graph with rational vertex
coordinates and paid edges. Let $N$ be a positive common multiple
of the denominators of all coordinates and edge lengths. The
dilation $x\mapsto Nx$ multiplies each coordinate and each length
by $N$ and preserves the embedding. This gives the required
integer drawing~\cite[Lemma~1.4]{PartI}.

\subsection{From quadrilateral insertion to disk extension}

The induction of Kemnitz and Harborth begins with a simple plane
triangulation~\cite{KH}. Let $n\geq 4$ be its number of vertices.
Since every face is triangular, Euler's formula gives $3n-6$
edges and hence $\sum_v(6-\deg v)=12$. Each vertex has degree
at least three, so the three outer vertices contribute at most
nine. Some interior vertex $v$ therefore has degree $d$ with
$3\leq d\leq5$~\cite[Lemma~1.8]{PartI}.

Deleting $v$ merges its incident faces into a bounded face with
a simple boundary cycle of length $d$. Triangulate this face by adding
diagonals within it. Once the smaller triangulation has been drawn
with paid edges in the same embedding, delete the added diagonals.
This exposes a simple polygon with
fixed rational vertices and side lengths. Each removed diagonal
has rational length and its open segment lies in the polygon's
strict interior~\cite[Lemmas~1.7 and~1.9 and Theorem~1.26]{PartI}.

An \emph{admissible insertion point} lies strictly inside this
polygon and its open segments to the boundary vertices lie
entirely in the strict interior. These segments can meet only at
the insertion point, since an overlap would put the nearer
boundary vertex on the longer open segment. Restoring $v$ thus
requires an admissible point with rational coordinates and
rational distances to the $d$ boundary vertices. For $d=3$,
the triangle-insertion result gives such a point in the strict
interior~\cite[Corollary~1.17]{PartI}.

Part~I also settles both cases for $d=4$. For a simple quadrilateral
with rational vertices, rational side lengths, and no three vertices
collinear, Theorem~A gives a rational point at rational distances
from all four corners on any specified open interior diagonal of
rational length. An interior diagonal has its open segment in the
polygon's strict interior. The two segments from the point to the
ends of the diagonal stay on it, and each segment to an opposite
corner runs through the interior of one of the two triangles.
This gives admissibility, including for concave quadrilaterals.

When three vertices are collinear, the quadrilateral is a triangle
with one subdivided side. The interior diagonal joins the vertex
subdividing that side to the opposite corner. With rational vertices,
side lengths, and interior-diagonal length, Theorem~B gives infinitely
many rational points at rational distance from all four vertices
in the strict interior. Convexity of the triangular region gives
admissibility. The open interior diagonal may contain no such point,
as the examples in Propositions~6.2 and~6.3
show~\cite[Lemma~1.20, Theorems~A and~B, and Propositions~6.2--6.3]{PartI}.

For a simple pentagon, Part~I proves that the visibility kernel has
nonempty interior. The kernel consists of points that can be joined
to every point of the closed polygonal region by a segment lying in
that region. Points in the interior of the kernel are admissible.
Example~1.25 of Part~I exhibits a pentagon with integer coordinates,
integer side lengths, and a triangulation by integer-length diagonals
whose open diagonals all miss the admissible set. The obstruction in
that example is geometric. The hypothesis in the conditional reduction
of Part~I is that every simple pentagon with integer coordinates and
integer side lengths admits an admissible rational point at rational
distance from its five vertices. Clearing denominators makes the
formulation for rational coordinates and side lengths equivalent
~\cite[Lemmas~1.12 and~1.15, Theorem~1.22, Conjecture~1.24, Example~1.25, and Theorem~1.26]{PartI}.

Our construction chooses a pentagonal boundary during the drawing
and fills a triangulated disk with that boundary. Two smaller extension
tasks place vertices along specified arcs and draw portions of the
disk. Paid chords then complete the intervening faces. The freedom
to choose the boundary replaces the five simultaneous distance
constraints of the fixed-pentagon insertion problem.

\subsection{Related work}

\paragraph{Integral drawings of graph classes.}
Geelen, Guo, and McKinnon showed that plane straight-line drawings
of planar graphs of maximum degree three can be approximated by
drawings with rational vertex coordinates and rational edge
lengths~\cite[Property~3.1 and Theorem~3.3]{GGM}. Biedl gave a
linear-time construction
of integer-coordinate, integer-length drawings on grids of linear
width and height for $3$-connected cubic planar graphs. She also
studied elimination orders that reduce the insertion problem
to at most three distance constraints~\cite{Biedl}. Sun used rigidity
theory to obtain integer edge lengths for planar $(2,3)$-sparse
graphs, including triangle-free planar graphs. He also studied
special classes of $4$-regular planar graphs~\cite{SunRigidity,SunQuartic}.
Benediktovich proved rational
approximation results for $3$-trees and for connected graphs of
maximum degree four with a vertex of smaller degree~\cite{Benediktovich}.
Chang and Sun corrected one of the earlier $4$-regular constructions
and proved that every $4$-regular planar graph has a plane
straight-line drawing with rational edge lengths. Scaling gives
integer edge lengths. Their Theorem~1 concerns edge lengths, and
they use the term \emph{fully rational} when the vertex coordinates
are also rational. For graphs with lower connectivity, they ask
whether the fully rational conclusion can be obtained as
well~\cite[Sections~1--2 and~5]{CS}.

B\"ungener, F\"orster, Kobourov, Miller, and Zink give linear-time
integral grid constructions with side lengths $O(n\log n)$ for
trees and $O(n^2\log n)$ for cactus graphs~\cite{BFKMZ}. Burger,
Harborth, and M\"oller construct families of plane integer-length
drawings of the tetrahedral, octahedral, and icosahedral graphs in
which the greatest common divisor of the edge lengths is
one~\cite{BHM}. Theorem~\ref{th:main} gives existence for arbitrary
planar graphs. The integer grid in its proof depends on the
denominators of the rational placements.

Tutte's convex drawing theorem and the work of Mchedlidze,
N\"ollenburg, and Rutter on extension from a prescribed convex
cycle provide precedents for fixing part of a drawing
~\cite{Tutte,MNR}. In our construction the prescribed data include
rational edge lengths and circular arcs for future boundary vertices.
For two triangles sharing an edge, positive angular slack means that
the two opposite angles sum to less than $\pi$, the strict form of
the local Delaunay condition~\cite{BS}. Section~\ref{sec:reserve}
allocates this slack to subsequent placements on the two sides.

\paragraph{Rational distances.}
Almering proved density of points at rational distance from the
vertices of a triangle with rational sides~\cite{Almering}. Berry
proved density for a noncollinear triple when one side length is
rational and the other two squared side lengths are rational
\cite{Berry}. Corvaja, Turchet, and Zannier give a density criterion
for three noncollinear centers that applies to every noncollinear
triple of rational points. They also study rational points on surfaces
of general type arising from distance constraints to four or more
fixed centers~\cite[Theorem~1.1 and Section~6]{CTZ}. Berry's work on
the unit square treats a particular four-distance problem~\cite{BerrySquare}.
Dubickas shows that an $n$-point plane configuration, with $n\ge 3$,
can be approximated by rational points with at least $3(n-2)$
rational pairwise distances~\cite{Dubickas}. The graph
problem prescribes which distances must be rational through its
edge set. In the related Erd\H{o}s--Ulam problem every pairwise
distance in a dense subset of the plane must be rational. Solymosi
and de Zeeuw study infinite rational-distance sets on algebraic
curves~\cite{SDZ}. Under Lang's conjecture, Ascher, Braune, and Turchet give a
uniform bound on the size of rational-distance sets in general
position. For a set of size $n$, their general-position assumption
excludes $n-4$ collinear points and $n-3$ concyclic
points~\cite[Theorem~1.1]{ABT}.

Part~I uses Love's elliptic-curve criterion for simultaneous distance
constraints on a line, including the torsion cases that occur for some
fixed quadrilaterals~\cite{Love,PartI}. Here we maintain explicit
exclusions on placed vertices, so the line placements fall within
the non-torsion case. For a circular placement, inversion reduces the
constraints to distances from two sites on the same side of a line.
The sites are at rational distance from each other. The geometric
hypotheses and Fermat's right-triangle theorem then rule out the
exceptional parameters. The resulting density allows placement in
the open intervals and arcs required by the construction.

\subsection{Contributions and proof strategy}

Augment the input to a triangulation and designate one face as the
exterior. The proof in Section~\ref{sec:reduction} draws the rest of
the triangulation inside a prescribed paid triangle. A separating
triangle splits the problem into two smaller triangulations. A
separating four-cycle lets us save a disk and draw a smaller
triangulation with two paid faces in its place. When there is no
such cycle, placing one vertex gives two paid triangles for the
remaining disk. In both cases the disk has four boundary vertices
and is drawn in the union of two paid triangles. A four-wheel is
filled by placing its hub on their common edge.

For the other quadrangular disks, removing one face and replacing
degree-three boundary vertices yields a disk with an induced
pentagonal boundary. We choose the positions of that boundary in
the course of these operations. Coning the boundary to a formal
exterior vertex gives a $5$-connected sphere triangulation. The link
of a boundary vertex supplies a path for one of the two triangular
extension tasks that fill the disk. Figure~\ref{fig:proof-roadmap}
shows where the two tasks enter the construction of
Section~\ref{sec:reduction}.

\begin{figure}[!tbp]
\centering
\begin{tikzpicture}[x=.90cm,y=.84cm,line cap=round,line join=round]
\foreach \stage/\offset/\heading in {
  1/0/{Two paid\\triangles},
  2/4.55/{Paid\\pentagonal rim},
  3/9.10/{Two extension\\tasks},
  4/13.65/{Filled\\disk}} {
  \begin{scope}[shift={(\offset,0)}]
    \coordinate (a) at (-1.65,0);
    \coordinate (f) at (-.62,.58);
    \coordinate (c) at (-.55,1.48);
    \coordinate (b) at (1.85,0);
    \coordinate (d) at (.45,-1.55);
    \coordinate (o) at (0,0);
    \ifnum\stage=1
      \path[active region] (a)--(c)--(b)--(d)--cycle;
      \draw[ink,thick] (a)--(c)--(b)--(d)--cycle;
      \draw[ink] (a)--(b);
    \else
      \ifnum\stage=2
        \path[active region] (a)--(f)--(c)--(b)--(d)--cycle;
        \path[finished region] (a)--(c)--(f)--cycle;
        \draw[rust!75,thin] (a)--(c);
      \fi
      \ifnum\stage=3
        \path[active region] (a)--(f)--(o)--cycle (b)--(d)--(o)--cycle;
        \path[receiver region] (f)--(c)--(o)--cycle (d)--(a)--(o)--cycle;
        \path[finished region] (c)--(b)--(o)--cycle;
      \fi
      \ifnum\stage<4
        \draw[ink!75] (a)--(o)--(c) (f)--(o)--(b) (o)--(d);
        \fill[ink] (o) circle (1.35pt);
      \else
        \coordinate (i0) at (-.77,.13);
        \coordinate (i1) at (-.37,.42);
        \coordinate (i3) at (.64,-.58);
        \coordinate (i4) at (-.43,-.50);
        \coordinate (j) at (-.20,-.13);
        \path[fill=rust!10] (a)--(f)--(c)--(b)--(d)--cycle;
        \draw[ink!68,thin] (i0)--(i1)--(o)--(i3)--(i4)--cycle
          (a)--(i0)--(f)--(i1)--(c)--(o)--(b)--(i3)--(d)--(i4)--(a)
          (j)--(i0) (j)--(i1) (j)--(o) (j)--(i3) (j)--(i4);
      \fi
      \draw[ink,thick] (a)--(f)--(c)--(b)--(d)--cycle;
      \fill[ink] (f) circle (1.35pt);
    \fi
    \foreach \corner in {a,b,c,d}{\fill[ink] (\corner) circle (1.35pt);}
    \node[ink,font=\small,align=center] at (.10,-2.19) {\heading};
  \end{scope}
}
\foreach \offset in {0,4.55,9.10}{
  \draw[ink!65,semithick,->,>=stealth,shift={(\offset,0)}] (2.05,0)--(2.69,0);
}
\end{tikzpicture}
\caption{The passage from a quadrangular attachment to a filled disk.
Opening the rim and sliding its degree-three vertices gives the
paid pentagonal rim. The slides are omitted in the sketch. The two
lightly shaded cells are the active triangles for the extension
tasks. Their paths return to the dotted receivers, where paid chords
complete the prescribed faces. The hatched triangle in the third
panel is already a face.}
\label{fig:proof-roadmap}
\end{figure}

In a task of Theorem~\ref{th:extension}, the target is a disk in a
$5$-connected sphere triangulation with a vertex outside the disk.
Initially only the three corners $p,q,z$ are placed, forming an
empty paid triangle. The target boundary consists of the edge $pq$
and two induced paths from $p$ and $q$ to their common tip $z$.
Each path with an internal vertex is assigned an arc of a neighboring
convex cyclic cell, its \emph{receiver}, whose chords are all paid.
The task includes angle bounds and conditions on contacts along one
of the paths. It returns a drawing of the prescribed disk by
modifying only the active triangle and its receivers.

Three ingredients make this extension recursive.
\begin{enumerate}
\item \emph{Rational placements and angle bounds.}
The placement rules preserve rationality and the exclusions needed
for later choices. In a split across a receiving side, angular
slack puts the opposite corner outside the receiver's circumdisk.
We choose a point on the prescribed arc, inside the active triangle,
at rational distance from that corner and every receiver vertex.
The split enlarges the receiver and preserves the reserve conditions
for the two new triangles.

\item \emph{Partitions that control boundary contacts.}
The partition leaves two smaller disks and a triangulated polygon
between them with no further vertices. In the $5$-connected sphere
triangulation, an external vertex adjacent to every vertex of an
induced boundary path makes that path clean. In other words, a strict
interior vertex of the disk has at most two neighbors on the path, and
any two are consecutive. On a new boundary path,
the order of transfers in the partition limits certain intervals
to at most two clean subpaths. This gives the required control
between crossings and up to the tip, with the final tip edge exempt.
A task with only one developing side needs no such condition.

\item \emph{Passing a crossing and finishing at the tip.}
A cross edge joins the two paths before they reach $z$. We prepare
the cells between successive cross edges by deferring selected
faces, then draw those cells in order and restore the deferred
faces by paid chords. At the terminal disk a contact with $z$ can
block a deferral. The special terminal construction sets aside
one sector until a smaller task places its third corner on the
required arc. Lemma~\ref{lem:terminal-return} shows that every
permitted return from that task leaves the sector with the reserves
needed to fill it.
\end{enumerate}

The main new step is Theorem~\ref{th:extension}, which combines
the partition of Lemma~\ref{lem:partition} with placements that keep
the same receiving cell available to successive tasks. The reduction
in Section~\ref{sec:reduction} prepares the two tasks so that the
extension theorem applies. The local insertion theorems in
Part~I motivate the problem, and its arithmetic on lines and
circles precedes the relative placement rules proved here.
Section~\ref{sec:arithmetic} states the result of Love used
in those rules~\cite{PartI,Love}.

\paragraph{Organization of the proof.}
Section~\ref{sec:arithmetic} gives the placement rules and the
angle bounds for using them. Section~\ref{sec:partition} proves the
partition and boundary contact lemmas. Sections~\ref{sec:relative}
and~\ref{sec:terminal-completion} use these tools to prove the
triangular extension theorem. Section~\ref{sec:reduction} shows how
that theorem fills the pentagonal disk and completes the proof
for all planar graphs.

\Needspace{7\baselineskip}
\section{Rational placements and angular reserves}\label{sec:arithmetic}

All placed labels denote distinct points in $\Q^2$. Two such points
\emph{pay} one another if their distance is rational. A segment is
\emph{paid} if its endpoints pay one another, and a triangle is
\emph{paid} if its three sides are paid. We call a triangle
\emph{positive} if it has positive area, and we specify its
orientation separately when needed. A circumdisk is the closed
disk bounded by the circumcircle.

\subsection{Placement rules}\label{sec:placement-rules}

In each rule, the geometry of the construction determines an open
set of permissible positions. The lemma gives a rational point
in that set with the required distances and preserves the conditions
for later placements. These conditions are defined in
Section~\ref{sec:invariant}. The geometric figures show the shapes
and incidences of the constructions. The lemmas supply the actual
rational placements.

\begin{lemma}[Relative placements]\label{lem:placements}
Let a finite set of old labels have distinct rational positions
satisfying \textup{(R)}, \textup{(G)} and \textup{(L)}. In each of
the following cases the new label can be placed at a rational
point in any nonempty open subset of the indicated domain,
preserving all three exclusions.
\begin{enumerate}
\item In the plane, the new label pays three prescribed noncollinear
old labels.
\item In the open part of a paid segment between two old labels, the
new label pays the endpoints and two prescribed distinct old labels
off the supporting line.
\item On the circumcircle of a cyclic polygon of old labels with all
chords paid, the new label pays all its vertices and a prescribed old
label $K$ strictly outside the circumdisk, provided $K$ pays two
distinct vertices of the polygon.
\end{enumerate}
Openness on a segment or a circle means relative openness.
\end{lemma}

Section~\ref{sec:line} proves density for two distance constraints
on a line. Section~\ref{sec:invariant} identifies the positions
to avoid, and Section~\ref{sec:circle} proves the three rules,
using inversion for the circular case. Section~\ref{sec:reserve}
gives the angle conditions for finding an open set at each split.

\subsection{Line density}\label{sec:line}

A rational point on a paid segment pays both endpoints. The
remaining question is whether it can pay two old points off the
line. As in the diagonal problem of Part~I~\cite[Section~3]{PartI},
the two distance conditions lead to an elliptic curve. The
proof identifies the real abscissas of the line with one branch
of that curve, where rational points are dense.

\paragraph{Love's non-torsion criterion.}
For $H,s\in\Q$, assume $s\ne0$ and
$(H,s)\notin\{(0,1),(0,-1)\}$. Consider the elliptic curve
\begin{equation}\label{eq:love-curve}
 E_{H,s}\colon\quad Y^2=X(X+1)(X+s^2)+H^2X^2.
\end{equation}
By Love~\cite[Theorem~1.4]{Love}, the rational point $(-1,H)$
has infinite order in $E_{H,s}(\Q)$ precisely when
\[
 H\ne0,\qquad s\notin\{1,-1\},\qquad
 4H^2s\notin\bigl\{(1-s^2)^2,-(1-s^2)^2\bigr\}.
\]

\Needspace{8\baselineskip}
\begin{lemma}[Density on a line]\label{lem:line}
Suppose the line is the horizontal axis of a rational orthonormal
frame, meaning that its origin and unit basis vectors have rational
coordinates. Let the two sites be $(p,\varepsilon b)$ and $(q,\eta d)$, where
$p,q\in\Q$, $b,d\in\Q_{>0}$, and $\varepsilon,\eta\in\{1,-1\}$.
Put $s=b/d$ and $H=(q-p)/d$. If
\begin{equation}\label{eq:generic}
 H\ne0,\qquad s\ne1,\qquad 4H^2s\ne(1-s^2)^2,
\end{equation}
then rational points paying both sites are dense on the line.
\end{lemma}
\begin{proof}
\emph{Density on the curve.}
Here $s=b/d>0$. The conditions in \eqref{eq:generic} give
$H\ne0$ and $s\notin\{1,-1\}$. Also $4H^2s>0$, so the
inequality in \eqref{eq:generic} excludes both exceptional
values in Love's criterion. Hence $P=(-1,H)$ has infinite order
on \eqref{eq:love-curve}. The quadratic factor
$X^2+(1+s^2+H^2)X+s^2$ has two distinct negative roots, since
$1+s^2+H^2>2s$. Together with the root at zero they give two
components of the real projective curve. The component containing
the point at infinity consists of that point and the affine
points with $X\geq0$. In particular, both real branches with
$X>0$ lie in the identity component.
The component group has order two, so $2P$ is an
infinite-order point of the identity component. The latter is
a compact connected one-dimensional Lie group, hence a circle
group. An infinite-order point generates a dense subgroup of
a circle group. Thus the integer multiples of $2P$ are
dense in the identity component~\cite[Lemma~2.7]{PartI}.

\emph{Returning to the line.}
For a real abscissa $a$ on the line, set
\[
 \alpha=\frac{a-p}{b},\qquad \beta=\frac{a-q}{d}=s\alpha-H,\qquad
 t=\alpha+\sqrt{1+\alpha^2},\qquad w=\beta+\sqrt{1+\beta^2}.
\]
The two distances are $b\sqrt{1+\alpha^2}$ and
$d\sqrt{1+\beta^2}$. To parametrize both square roots, put $X=stw$.
Since $t,w>0$, we have $X>0$. Substituting $w=X/(st)$ into
$2H=s(t-t^{-1})-(w-w^{-1})$ gives
\begin{equation}\label{eq:line-lift}
             s(X+1)t^2-2HXt-\frac{X(X+s^2)}{s}=0 .
\end{equation}
Completing the square gives \eqref{eq:love-curve}, with
$Y=s(X+1)t-HX$. The positive root of \eqref{eq:line-lift}
has $Y>0$ because the other root is negative.

Conversely, at a point of \eqref{eq:love-curve} with $X,Y>0$, set
\[
             t=\frac{Y+HX}{s(X+1)},\qquad w=\frac{X}{st}.
\]
Both are positive since $Y^2-H^2X^2=X(X+1)(X+s^2)>0$.
They satisfy \eqref{eq:line-lift}, so the values
$\alpha=(t-t^{-1})/2$ and $\beta=(w-w^{-1})/2$ satisfy
$s\alpha-\beta=H$. This recovers $a=p+b\alpha=q+d\beta$.
The constructions are continuous inverses on the real line
and the branch $X,Y>0$. At a rational point on that branch,
$a,t,w$ are rational, and the two square roots are
$(t+t^{-1})/2$ and $(w+w^{-1})/2$.
Applying the inverse map to the dense rational subset of the
branch gives the claimed density on the line.
\end{proof}

\subsection{Relative exclusions}\label{sec:invariant}

The next conditions keep future placement problems in the range of
the density argument. They concern all currently placed labels,
including temporary ones.
\begin{center}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Condition & Role in future placements \\
\midrule
\textup{(R)} & Excludes right angles when checking preservation of the conditions. \\
\textup{(G)} & Supplies a suitable center of inversion for a circular placement. \\
\textup{(L)} & Keeps the two distance constraints on a paid line in the non-torsion case. \\
\bottomrule
\end{tabularx}
\end{center}
A radial line at a point of a circle passes through that point and
the center.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item[\textup{(R)}] No right angle occurs among three distinct labels.
\item[\textup{(G)}] For distinct labels $I,J,Z,K$ with $I,J,Z$ noncollinear
and $K$ strictly outside their circumdisk, at least one of $IK$ and $JK$
is neither radial nor tangent at its circle endpoint.
\item[\textup{(L)}] No label is the midpoint of two others. For each line
through two labels, use an orthonormal frame with that line as its horizontal
axis. For any two distinct off-line labels $(p,b),(q,d)$ in this frame,
with signed heights $b,d$, require
\[
 p\ne q,\qquad b^2\ne d^2,\qquad
 4bd(p-q)^2\ne\pm(b^2-d^2)^2 .
\]
Both equalities in the last test are forbidden.
\end{enumerate}
Changing the origin along the line or reversing either axis preserves
the tests in \textup{(L)}. With $s=|b|/|d|$ and $H=(q-p)/|d|$, the
last test in \textup{(L)} gives $4H^2s\ne(1-s^2)^2$, and the first two
give $H\ne0$ and $s\ne1$. Deleting or renaming labels preserves all
three exclusions.

\begin{lemma}[Preservation of exclusions]\label{lem:exclusions}
Let a finite set of old labels have distinct positions satisfying
\textup{(R)}, \textup{(G)} and \textup{(L)}. The positions forbidden
for a new label in the plane lie in a finite union of zero sets
of nonzero polynomials. On a line through two old labels, or on
a circle through three old labels, only finitely many positions
are forbidden.
\end{lemma}
\begin{proof}
There are finitely many assignments of the old labels to the roles
in each test. For each assignment we describe the locus where the
new label violates the test. Coincidences with old labels and new
midpoint relations give finitely many points. Every other violation
involves the new label in one of the roles below.

\emph{Condition \textup{(L)} with a moving line.}
Suppose the new label and an old label $I$ determine a line,
and $U,V$ are the old sites. With origin $I$ and unit direction $e$
along that line, the signed heights are $\det(e,U-I)$ and
$\det(e,V-I)$. Projection equality is $(U-V)\cdot e=0$, and
equality of absolute heights factors as
\[
      \det(e,U-V)\det(e,U+V-2I)=0 .
\]
Distinctness gives $U-V\ne0$, and the midpoint exclusion gives
$U+V-2I\ne0$. The two quartic tests are homogeneous polynomials
in the components of $e$. For noncollinear $I,U,V$, evaluation
in direction $IU$ gives one zero height and one nonzero height.
For collinear $I,U,V$, evaluation perpendicular to their line
gives coincident projections and distinct absolute heights.
In each evaluation the term $(b^2-d^2)^2$ is nonzero and the
term $4bd(p-q)^2$ vanishes. Both quartic polynomials are therefore
nonzero.

These tests give finitely many directions through $I$. The bad
locus is contained in their union of lines. If one of these lines
is the line of placement, it already passes through two old labels.
Then \textup{(L)} holds on it for the two fixed sites whenever
they are both off the line, as the test requires. Thus that line
contributes no forbidden positions, and each remaining line meets
a placement line or circle only finitely often.

\emph{Condition \textup{(L)} with a fixed line.}
Fix the old line and the old off-line site $(q,d)$, with $d\ne0$,
and let the new site be $(p,b)$. If a line of placement were an
equal-height line $b=\pm d$, one of its two old labels would be an
off-line site distinct from $(q,d)$ and would violate the old
\textup{(L)}. The same argument applies to the projection line $p=q$
if it contains an old label off the fixed line distinct from
$(q,d)$. In the remaining case the two old labels on $p=q$ would
have to be the old site and its foot on the fixed line. Together
with any other old label on the fixed line they would violate
\textup{(R)} at the foot. Thus the equal-height and projection
lines meet the line or circle of placement only finitely often.

The quartic curves
$4bd(p-q)^2\mp(b^2-d^2)^2=0$ contain no line. On a nonhorizontal
line the term in $b^4$ gives a nonzero coefficient of degree four.
On a horizontal line with $b\ne0$ the term in $(p-q)^2$ has
nonzero coefficient, and at $b=0$ the constant term is nonzero.
On a circle of radius $\rho>0$, write its coordinates as
$p=p_0+\rho\cos\varphi$ and $b=b_0+\rho\sin\varphi$.
The term in $b^4$ has a nonzero $\cos(4\varphi)$ coefficient,
whereas the terms of degree at most three have frequencies at
most three. The restriction is therefore a nonzero trigonometric
polynomial, which has finitely many zeros on the circle.

\emph{Condition \textup{(R)}.}
A fixed old pair forbids its diameter circle and the two lines
perpendicular to its segment at the endpoints. A circle of
placement contains at least three old labels, so if it were that
diameter circle, an old label distinct from the pair would give a
right angle. If a line of placement were one of the perpendiculars,
it would contain an old label distinct from the corresponding
endpoint. That label and the old pair would again give a right angle.

\emph{Condition \textup{(G)}.}
If $K$ is the new label, a failure lies at the intersection of a
radial or tangent line at $I$ with one at $J$. Tangents at distinct
points cannot coincide, and a radial line contains the center
whereas a tangent line does not. Coincident radial lines would
make $IJ$ a diameter and give a right angle at $Z$. All such
intersections thus give finitely many points.

If $Z$ is the new label, failure at $I$ puts the center on $IK$ or
on the perpendicular to $IK$ through $I$. The center also lies on
the perpendicular bisector of $IJ$, which does not contain $I$.
This gives at most two candidate centers and two corresponding
circles through $I,J$. If a candidate circle is the circle of
placement, it contains an old label distinct from $I,J$.
Using that label in place of $Z$ yields the same circle and the
same test of $IK,JK$. Thus the old \textup{(G)} excludes failure
on a coincident circle. Any other candidate intersects a
placement line or circle in finitely many points.

If $I$ is the new label, failure at $J$ restricts the center to the
intersection of the perpendicular bisector of $JZ$ with $JK$ or
its perpendicular through $J$. Again there are at most two circles.
On each circle for which $K$ is exterior, the radial line through
$K$ meets the circle in at most two points, and $K$ has at most
two points of tangency.
This gives finitely many possibilities for $I$. Interchanging
$I$ and $J$ handles the remaining role.

Points, lines, circles, and the quartics above are all contained in
proper polynomial zero sets. Their finite union has empty interior.
The intersection arguments establish the finite exclusions on each
line and circle of placement.
\end{proof}

\subsection{Proof of the placement rules}\label{sec:circle}

We use the classical descent recorded in
Part~I~\cite[Lemmas~2.8--2.9]{PartI}.

\begin{lemma}[Fermat's right-triangle theorem]\label{lem:fermat}
The area of a nondegenerate right triangle with rational side lengths
is never a square in $\Q$.
\end{lemma}
\begin{proof}
Clearing denominators multiplies the area by a square. If there
is a counterexample, choose one with integer sides and least
hypotenuse. Dividing the sides by a common divisor also
preserves square area, so this triangle is primitive. Its legs
are $2mn,m^2-n^2$, and its
hypotenuse is $m^2+n^2$, with $m>n>0$ coprime and of different parity.
The area is $mn(m+n)(m-n)$. Coprimality of $m,n$ implies that both
are coprime to $m+n$ and $m-n$. These two odd factors are coprime
to each other because any common divisor divides $2m$ and $2n$.
The area is an integer and a rational square, hence an integer
square. The four pairwise coprime factors must each be squares.
Write
$m=u^2$, $n=v^2$, $m+n=w^2$, and $m-n=t^2$, taking all roots
positive. If the square $m$ were even then it would be $0$ modulo~$4$
and the odd square $n$ would be $1$ modulo~$4$. This would make
$m-n=t^2$ congruent to $3$ modulo~$4$, an impossibility.
Thus $v$ is even and $w,t$ are odd. Since $w>t$, the integers
\[
                        \frac{w+t}{2},\qquad \frac{w-t}{2}
\]
are positive. Their squared lengths sum to $(w^2+t^2)/2=m=u^2$.
They are the legs of a right triangle of area
$(w^2-t^2)/8=(v/2)^2$ with hypotenuse
$u<m^2+n^2$, contrary to minimality.
\end{proof}

In particular, three rational squares cannot be in arithmetic
progression with positive square difference. Indeed, if the squares
are $\ell^2,m^2,n^2$ with nonnegative roots, then
$(n-\ell)^2+(n+\ell)^2=4m^2$. The right triangle with legs
$n-\ell,n+\ell$ would have area $(n^2-\ell^2)/2$, equal to the
common difference.

\begin{proof}[Proof of Lemma~\ref{lem:placements}]
\emph{Planar choice.}
Choose a nonempty open subset disjoint from the closed polynomial
loci in Lemma~\ref{lem:exclusions}. Let $I,U,V$ be the three sites.
The directions of lines through $I$ meeting this open set contain
an open interval of directions. Discard the lines through $U$ or
$V$ and those failing the tests for $U,V$ in \textup{(L)}.
The moving-line argument in Lemma~\ref{lem:exclusions} gives
only finitely many discarded directions. Rational unit vectors are
dense by the rational parametrization of the unit circle. Choose
one of the remaining directions with a rational unit vector.
Together with its quarter-turn and origin $I$, this gives a
rational orthonormal frame. By Lemma~\ref{lem:line} we can choose
a point paying $U,V$ in the open part of the line in our subset.
Its distance to $I$ is the absolute value of its rational abscissa.

\emph{Segment choice.}
Use one of the endpoints as origin and divide the vector to the
other by the rational segment length to obtain the first unit
vector. Its quarter-turn completes a rational orthonormal frame.
Condition \textup{(L)} and Lemma~\ref{lem:line} give density of
points paying the two off-line sites. The distances to the
endpoints are absolute differences of rational abscissas.
By Lemma~\ref{lem:exclusions} only finitely many positions
on the line need be avoided.

\emph{Circular choice.}
Let $I,J$ be two polygon vertices that $K$ pays. Applying
\textup{(G)} with a third polygon vertex, and interchanging
$I,J$ if necessary, we may assume $IK$ is neither radial nor
tangent at $I$. We invert at $I$ to obtain a line problem.
The circumcenter $O$ is rational by the perpendicular bisector
equations, and the radius $r$ is rational by the circumradius
formula applied to any triangle of three polygon vertices. Its
side lengths and area are rational. Use origin $I$ and unit
vector $(O-I)/r$, together with its quarter-turn, as a rational
orthonormal frame. In this frame inversion sends each nonzero
vector $F$ to $F'=F/|F|^2$.

The circle has equation $|F|^2=2r F_x$, so inversion maps the
punctured circle onto the line $x=1/(2r)$. Exteriority gives
$|K|^2>2rK_x$, so the sites $0,K'$ are strictly on the same side
of this line. Their separation $|K'|=1/|K|$ is rational because
$K$ pays $I$.
The perpendicular distances to the line are $b=1/(2r)$ and
$d=1/(2r)-K'_x$, in the order $0,K'$. They are
positive and distinct because $K_x\ne0$. The difference
$\Delta$ of the projections along the line is nonzero because
$K_y\ne0$. These two nonvanishing coordinates follow from the
choice of $I$ with $IK$ neither radial nor tangent. The image
line admits a rational orthonormal frame, for example with origin
$(1/(2r),0)$ and first unit vector $(0,1)$. In that frame
$s=b/d$ and $H^2=\Delta^2/d^2$. If the last excluded equality
in \eqref{eq:generic} held, we would have
\[
 4bd\Delta^2=(b^2-d^2)^2,\qquad
 |K'|^2=(b-d)^2+\Delta^2
        =\frac{(b-d)^2}{4bd}\big((b+d)^2+4bd\big).
\]
As $\Delta\ne0$, the first equation makes $2\sqrt{bd}$ rational.
The second then writes $(b+d)^2+4bd$ as the square of the
rational number $2|K'|\sqrt{bd}/|b-d|$. Together with $(b-d)^2$
and $(b+d)^2$, this gives three rational squares in progression
with positive square difference $4bd$, contradicting
Lemma~\ref{lem:fermat}. This is the square-progression obstruction
used in the circular quadrilateral analysis of
Part~I~\cite[Lemma~2.9 and Section~5]{PartI}.

Lemma~\ref{lem:line} now supplies a dense set of rational points
$T'$ on the image line paying both $0$ and $K'$. The inverse image
$T=T'/|T'|^2$ is rational. The distance identities
$|T|=1/|T'|$ and $|T-K|=|T|\,|K|\,|T'-K'|$ give the two
required rational distances. The latter identity follows by
squaring both sides and expanding. For each polygon vertex $U\ne I$,
discard the finitely many coincidences and use the circumradius
formula in the noncollinear triangle $IUT$ to obtain
\[
           |UT|=\frac{4r\,\operatorname{area}(IUT)}{|IU|\,|IT|},
\]
The area is rational because the vertices are rational, and the
denominator is rational because $U$ and $T$ each pay $I$.
Inversion is a homeomorphism between the punctured circle and
the image line. Every nonempty open subset of the circle contains
an open arc avoiding $I$. Take an inverse image there avoiding the
finitely many positions excluded by Lemma~\ref{lem:exclusions}.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Angular reserves for cyclic polygons}\label{sec:reserve}

A \emph{receiving polygon} is a strictly convex cyclic cell of the
current straight-line subdivision with all chords between its vertices
paid. Its \emph{charge} on a side is the angle subtended by the side
at any other vertex. This is independent of the vertex by the
inscribed angle theorem, since all the other vertices lie on the
same side of the chord. An \emph{active triangle} is an empty paid
triangular cell awaiting further subdivision.

Let a receiver and an active triangle $IJk$ share the side $IJ$.
A split $[IJ;k;t]$ places $t$ on the receiver circle strictly
inside $IJk$, on the open $IJ$ arc that contains no old receiver
vertices (Figure~\ref{fig:split-guide}). The receiver gains the
triangle $IJt$, and $Itk$ and $Jtk$ are the new active triangles.
Every unchanged receiver side keeps its charge, as one can
measure it at an old vertex. Measuring the charges on $It$
and $tJ$ at the same old vertex distinct from $I,J$ shows that
they sum to the old charge on $IJ$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[scale=.76,line cap=round,line join=round]
\coordinate (I) at (-2,0);
\coordinate (J) at (2,0);
\coordinate (k) at (0,2.8);
\coordinate (t) at (0,1);
\coordinate (U) at (-2,-3);
\coordinate (V) at (0,-4);
\coordinate (S) at (2,-3);
\path[receiver region] (I)--(U)--(V)--(S)--(J)--(t)--cycle;
\path[active region] (I)--(t)--(k)--cycle (J)--(k)--(t)--cycle;
\draw[ink,thick] (I)--(k)--(J) (I)--(U)--(V)--(S)--(J) (I)--(t)--(J) (t)--(k);
\draw[sea!70!black,dashed] (I)--(J);
\draw[rust!68!ink,thin,dashed] (I)--(V)--(J);
\draw[rust,semithick] (k) ++(-125.54:.59) arc[start angle=-125.54,end angle=-54.46,radius=.59];
\draw[rust,semithick] (V) ++(63.43:.60) arc[start angle=63.43,end angle=116.57,radius=.60];
\node[rust,font=\small,fill=MidnightBlue!9,inner sep=1pt] at (.29,1.96) {$C$};
\node[rust,font=\small,fill=sea!13,inner sep=1pt] at (0,-3.13) {$\theta$};
\node[sea,font=\small,fill=sea!13,inner sep=1.5pt] at (0,-2.12) {enlarged receiver};
\draw[sea!85!black,thin,densely dotted]
  plot[domain=143.130102:36.869898,samples=45]
  ({2.5*cos(\x)},{-1.5+2.5*sin(\x)});
\node[MidnightBlue,font=\small] at (-.83,1.10) {$Itk$};
\node[MidnightBlue,font=\small] at (.83,1.10) {$Jtk$};
\vertex{I}{left}\vertex{J}{right}\vertex{k}{above}\vertex{t}{above right}
\vertex{V}{below}
\end{tikzpicture}
\caption{A split across $IJ$. The marked angles are
$C=\angle IkJ$ and $\theta=\angle IVJ$, the receiver charge at an
old vertex $V$. The inequality $C+\theta<\pi$ puts $k$ outside
the receiver's circumdisk. The point $t$ lies on the dotted arc
inside $IJk$. The receiver gains $IJt$, and $Itk,Jtk$ remain active.}
\label{fig:split-guide}
\end{figure}

\paragraph{Exteriority across a chord.}
Let the receiver have charge $\theta$ on $IJ$ and let
$C=\angle IkJ$. Then $k$ is strictly outside its circumdisk
exactly when $C+\theta<\pi$. For the calculation set
$I=(0,0)$, $J=(\ell,0)$, and $k=(x,y)$ with $y>0$.
At any old receiver vertex $(u,v)$ distinct from $I,J$ we
have $v<0$. Taking the dot product of the rays to $I,J$
and dividing by the absolute value of their determinant gives
\[
                       \cot\theta=\frac{u^2-\ell u+v^2}{-\ell v}.
\]
The circle is therefore $x^2-\ell x+y^2+\ell y\cot\theta=0$.
The same calculation at $k$ gives $\cot C=(x^2-\ell x+y^2)/(\ell y)$.
Thus the power of $k$ with respect to the circle is
$\ell y(\cot C+\cot\theta)$. Since
$\cot C+\cot\theta=\sin(C+\theta)/(\sin C\sin\theta)$
and $0<C,\theta<\pi$, its sign is positive exactly when
$C+\theta<\pi$. This is the exteriority required by the
circular placement in Lemma~\ref{lem:placements}.

The inequality $C+\theta<\pi$ allows a split on $IJ$. The
two new triangles also need room for future splits. We keep
track of this room by distributing the available angle bounds
among the active triangles.

\paragraph{Slacks and shares.}
For each side of an active triangle, its \emph{slack} is $\pi$
minus its opposite angle and minus the outside contribution.
For a permanently retained side the outside contribution is zero,
and any two incident active triangles are accounted for independently.
For a side that can still split, the outside contribution is the
opposite angle of the adjacent active triangle or the charge of the
adjacent receiver.

A \emph{share} is the amount of slack assigned to one triangle on
one side. The \emph{reserve conditions} require a positive share on
each side and a sum greater than $\pi$ in each active triangle.
The share on a side is at most its slack. If two active triangles
share a side that can still split, the sum of their shares on that
side is at most the common slack.

\begin{lemma}[Reserve tests]\label{lem:reserve-tests}
Consider one active triangle or two active triangles with a common
unretained side. Assume the full slack on each perimeter side is
available to the triangles under consideration. For a single
triangle, the reserve conditions hold exactly when all three
slacks are positive and the outside contributions sum to less
than $\pi$. For two triangles, let $d$ be the slack on the common
side and $l,r$ the sums of the two perimeter slacks of each
triangle, respectively. The reserve conditions hold exactly
when all five slacks are positive and
\[
             l+d>\pi,\qquad r+d>\pi,\qquad l+r+d>2\pi .
\]
\end{lemma}
\begin{proof}
For one triangle the sum of the slacks is $2\pi$ minus the
sum of the outside contributions. The slacks themselves can be
used as shares when the tests hold.

For two triangles, the sums of shares in the first triangle,
the second triangle, and the pair are bounded above by $l+d$,
$r+d$, and $l+r+d$, respectively. Conversely give each triangle
its full perimeter slacks, and divide $d$ into shares $x,d-x$.
The conditions $0<x<d$, $l+x>\pi$, and $r+d-x>\pi$ are equivalent
to choosing $x$ in the interval
\[
      \bigl(\max(0,\pi-l),\ \min(d,r+d-\pi)\bigr).
\]
Each lower bound is strictly below each upper bound by the
three hypotheses and $d>0$, so such an $x$ exists.
\end{proof}

Under positivity of the five slacks, the first two inequalities
for a pair are the single-triangle tests using the opposite angle
in the neighboring triangle as the outside contribution across the
common side. For the last inequality the five slacks sum
to $3\pi$ minus the total outside charge on the four perimeter
sides, since the two triangles contribute $2\pi$ in angles.
Thus that inequality is equivalent to total perimeter charge
less than $\pi$. Existing shares remain feasible when a side
is permanently retained, when a neighboring contribution is
deleted, or when an active neighbor is replaced by a receiver
with the same contribution.

\begin{lemma}[Preservation of reserves]\label{lem:reserve}
Suppose the placed labels satisfy \textup{(R)}, \textup{(G)} and
\textup{(L)}, and the active triangles satisfy the reserve
conditions. At any unretained side $IJ$ shared by an active
triangle $IJk$ and a receiving polygon, one can choose a split
$[IJ;k;t]$ that preserves all three exclusions and the reserve
conditions. The new label pays $k$ and all vertices of the
receiver.
\end{lemma}
\begin{proof}
\emph{The arc inside the triangle.}
Let $A,B,C$ be the angles of $IJk$ at $I,J,k$,
and $\theta$ the charge on $IJ$. Put $d=\pi-C-\theta$,
the positive slack on $IJ$, and $r=\pi-d=C+\theta$.
The chord test puts $k$ strictly outside the circumdisk.
On the receiver arc on the triangle side of $IJ$ we have
$\angle ItJ=\pi-\theta$. The parameter $\alpha=\angle tIJ$
runs from $0$ to $\theta$, with $\angle tJI=\theta-\alpha$.
For each $0<\alpha<\theta$ the rays at $I,J$ with these angles
meet at a unique point of the arc, by the inscribed angle theorem.
The point is strictly inside $IJk$ exactly when both rays are
strictly between the sides at their respective corners. Thus
\[
        \max(0,\theta-B)<\alpha<\min(\theta,A).
\]
This interval is nonempty since $\theta<A+B$.

\emph{The changes on the old sides.}
Write $\lambda=\angle Itk-B$ and $\mu=\angle Jtk-A$ for the
increases in the opposite angles on $Ik,Jk$, respectively.
The angles around $t$ give
$\angle Itk+\angle Jtk=2\pi-\angle ItJ=\pi+\theta$, so
$\lambda+\mu=r$. Also, the angle sum in $Itk$ gives
\[
                    \lambda=C+\alpha-\angle Ikt .
\]
As $\alpha$ approaches its lower endpoint, $t$ tends to $J$
if that endpoint is zero, and otherwise to the intersection
of the receiver circle with the open segment $Jk$. In the second
case the limit lies on $Jk$ since $\angle tJI\to B$, and is
distinct from $k$ by exteriority. Thus $\angle Ikt\to C$ at
this end of the arc and $\lambda\to L=\max(0,\theta-B)$.
In the interior of the arc, $\angle Ikt<C$ and $\alpha>L$,
so $\lambda>L$. Exchanging $I$ and $J$ gives $\mu>M=\max(0,\theta-A)$
throughout the arc and $\mu\to M$ at the other end.
Consequently the continuous function $\lambda$ has range
$(L,r-M)$, by its endpoint limits and the intermediate value
theorem.

\emph{Choosing a split within the available shares.}
Let $a,b,c$ be feasible old shares on $Ik,Jk,IJ$, respectively.
Since $a+b+c>\pi$ and $c\le d$, we have $a+b>r$.
Also $b\le\pi-A$ and $a\le\pi-B$, so
\[
             a>\max(0,A-d)=L,\qquad b>\max(0,B-d)=M .
\]
Together with $L+M<r$, these inequalities make
\[
         \bigl(\max(L,r-b),\ \min(r-M,a)\bigr)
\]
nonempty. Its preimage on the arc is open and nonempty by the
range calculation. There both $\lambda<a$ and $\mu<b$ hold.
The circular rule of Lemma~\ref{lem:placements} applies because
$k$ is exterior and the old sides $Ik,Jk$ are paid. Choose
$t$ in this preimage, paying $k$ and every old receiver vertex.

\emph{Reserves after the split.}
On $Ik,Jk$ the slacks decrease by $\lambda,\mu$, respectively.
On $It$ the receiver contribution is $\angle IJt=\theta-\alpha$,
and the contribution from $Itk$ is $\angle Ikt$. The resulting
slack is $\pi-(\theta-\alpha)-\angle Ikt=d+\lambda$ by the
formula for $\lambda$. Likewise the slack on $Jt$ is $d+\mu$.
On the new common side $tk$ the opposite angles are $A-\alpha$
and $B-\theta+\alpha$, so its slack is $r=\lambda+\mu$.
Assign the shares as follows.
\[
\begin{array}{c|ccc}
 \text{triangle} & \text{old side} & \text{side on receiver} & tk \\
 \hline
 Itk & a-\lambda & d+\lambda & \mu \\
 Jtk & b-\mu & d+\mu & \lambda
\end{array}
\]
All entries are positive. The sums are $\pi+a-\lambda$
and $\pi+b-\mu$, both greater than $\pi$. On $Ik,Jk$ the
share decreases by exactly the loss of slack, leaving any
neighboring share feasible. Along every other old receiver side
the charge is unchanged. Thus the shares elsewhere in the
subdivision still satisfy the reserve conditions.
\end{proof}

\section{Partitions of triangulated disks}\label{sec:partition}

Triangle names specify vertex sets, and orientations come from the
embedding. Throughout this section, $H$ is a union of closed faces of
a finite simple $5$-connected sphere triangulation $G$. The union is
homeomorphic to a closed disk, and at least one vertex of $G$ lies
outside it. The \emph{link} of a sphere vertex is the cycle of
its neighbors in the order of its incident faces. A vertex is
\emph{strict} in $H$ if it is in the interior of this disk.
The full star of a strict vertex, consisting of all its
incident closed faces in $G$, lies in $H$. Paths, adjacency, and
inducedness in $H$ refer to the edges of its faces, including the
boundary edges. Edges of $G$ outside $H$ are considered only when
specified.

Every three-cycle in $G$ bounds a face. Otherwise each open side
contains a vertex, and deleting the three cycle vertices disconnects
the graph. An induced four-cycle would likewise disconnect $G$ on
deleting its vertices, since triangulating an open side with no
vertices would require a chord.

\begin{lemma}[Connectivity criterion for sphere triangulations]\label{lem:five-connectivity}
A simple sphere triangulation on at least six vertices is
$5$-connected if every three-cycle bounds a face and there is no
induced four-cycle.
\end{lemma}
\begin{proof}
Suppose there is an inclusion-minimal vertex cut $S$ of size at
most four. Each $x\in S$ has a neighbor in every component of the
graph with $S$ deleted, since restoring $x$ reconnects the graph.
If the cyclic link of $x$ contained at most one other member of
$S$, or exactly two consecutive members, its surviving link would
be connected. All neighbors of $x$ outside $S$ would then lie in
one component. Thus each $x$ has at least two neighbors in $S$,
and if it has exactly two, they are nonconsecutive in its link.
In particular $|S|\ge3$.

If $|S|=3$, the three vertices form a facial triangle, giving
two consecutive link neighbors at each vertex. If $|S|=4$, the
minimum degree bound on the graph induced by $S$ forces a triangle
or a chordless four-cycle. The four-cycle is excluded. At each
vertex of the triangle, its two triangle neighbors are consecutive
in its link by faciality, so it must also be adjacent to the fourth
cut vertex. This gives a tetrahedral subgraph. Since the sphere
has more than four vertices, at least one triangular region of
this subgraph contains another vertex, and its boundary is a
nonfacial three-cycle. This contradiction rules out $S$.
\end{proof}

For a vertex set $S$ in a graph $J$, an \emph{external neighbor} of
$S$ is a vertex of $J$ outside $S$ adjacent to some member of $S$.
Every nonempty set of strict vertices of $H$ has at least five
external neighbors in $H$. The full-star property puts all of its
neighbors from $G$ in $H$. Removing its external neighbors separates
the set from the vertex outside $H$, so $5$-connectivity gives the bound.

\subsection{Partition with prescribed paths}

The partition below keeps each prescribed path on the boundary
of its own subdisk. Each subdisk has a second boundary path,
called its \emph{free path}. These two induced paths bound a
middle polygon with the closing edge of the original boundary.
All vertices of the middle polygon lie on its boundary. Once
the two free paths appear in the prescribed boundary order on a
common receiver, its faces can be drawn using paid chords
(Figure~\ref{fig:partition-guide}).

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.03cm,y=.92cm,line cap=round,line join=round]
\coordinate (o) at (0,2.05);
\coordinate (d) at (-2.03,-1.28);
\coordinate (e) at (2.03,-1.28);
\coordinate (a) at (-2.20,.80);
\coordinate (b) at (-2.47,-.34);
\coordinate (c) at (2.48,.12);
\coordinate (v) at (-.9,.18);
\coordinate (u) at (.9,.18);
\fill[MidnightBlue!10] (o)--(a)--(b)--(d)--(v)--cycle;
\fill[sea!13] (o)--(c)--(e)--(u)--cycle;
\fill[rust!12] (o)--(v)--(d)--(e)--(u)--cycle;
\draw[ink,thick] (o)--(a)--(b)--(d)--(e)--(c)--cycle;
\draw[ink!65,thin] (a)--(v)--(b) (u)--(c);
\draw[MidnightBlue,thick] (o)--(v)--(d);
\draw[sea,thick] (o)--(u)--(e);
\draw[rust!80!ink,thick,densely dashed] (v)--(u)--(d);
\vertex{a}{left}\vertex{b}{left}\vertex{c}{right}
\vertex{v}{above left}\vertex{u}{above right}
\vertex{o}{above}\vertex{d}{below left}\vertex{e}{below right}
\node[font=\small,text=MidnightBlue] at (-.78,.92) {$V$};
\node[font=\small,text=sea] at (.78,.92) {$U$};
\node[font=\small,text=rust] at (.84,-.84) {middle};
\end{tikzpicture}
\caption{A disk formed by the closed stars of adjacent vertices
$v,u$ of an icosahedron. The prescribed paths are $D=(o,a,b,d)$
and $E=(o,c,e)$, with joining edge $de$. The free paths
$V=(o,v,d)$ and $U=(o,u,e)$ bound the middle polygon with $de$.
The dashed diagonals give the middle faces $ovu$, $vdu$, and
$due$. The two assigned disks share only $o$.}
\label{fig:partition-guide}
\end{figure}

\begin{lemma}[Partition with prescribed paths]\label{lem:partition}
Suppose the boundary of $H$ consists, in order, of a path $D$ from
$o$ to $d$, the edge $de$, and the reverse of a path $E$ from $o$ to
$e$. The paths meet only at $o$ and each has at least two edges.
The only edge of $H$ joining a vertex of $D$ other than $o$ to a
vertex of $E$ other than $o$ is $de$. No strict vertex is adjacent
to an internal vertex of $D$ and an internal vertex of $E$.
Chords within either prescribed path are allowed.

There are two subdisks of $H$ whose graphs are induced on their
respective vertex sets in $H$. Their boundaries are $D$ together
with a free path $V$ from $o$ to $d$, and $E$ together with a
free path $U$ from $o$ to $e$. Both free paths are induced in
$H$. The subdisks meet only at $o$ and together contain all
vertices of $H$. The remaining faces triangulate the polygon with
boundary $V$, $de$, and the reverse of $U$, using only its boundary
vertices. The construction assigns vertices by transfers from the
$D$ side to the $E$ side.
\end{lemma}
\begin{proof}
\emph{Protected vertices.}
Mark the vertices on each prescribed path for its side. On the
$D$ side, the protected set consists of the $D$ marks and the
strict vertices of $H$ adjacent to an internal $D$ mark. Define
the protected set for $E$ in the same way. These sets meet only
at $o$ by the hypothesis on strict vertices.

The link in $H$ of an internal mark $v$ of $D$ is the path of
its neighbors from its predecessor to its successor on $D$,
in order through the faces incident with $v$. All of its
vertices are $D$-protected. A strict vertex on this link is
protected through its edge to $v$. Any boundary vertex on it
is on $D$, by the hypothesis on edges between the two paths.

The graph on the $D$-protected vertices is connected and stays
connected after deleting one vertex. The surviving marks stay
joined along $D$ unless the deleted vertex is an internal mark.
In that case its link joins the two remaining pieces of $D$.
A surviving protected vertex off $D$ either has a surviving
internal mark as a neighbor or lies on that link, which leads
to the predecessor and successor of the deleted mark.

A protected vertex off $D$ can still reach a mark within the
protected graph after deleting any two other vertices. Choose
an internal mark $v$ adjacent to that vertex. If $v$ survives,
the edge to $v$ suffices. If $v$ is deleted, the two subpaths
along its link to the predecessor and successor marks share
only their starting vertex, so at least one survives the other
deletion. It follows that every nonempty set of unmarked
$D$-protected vertices has at least three external neighbors
in the protected graph. Otherwise deleting those neighbors
would prevent the set from reaching any mark. Both the
connectivity and the neighbor bound hold for $E$ by symmetry.

\emph{Transfers.}
Start the $E$ side with its protected vertices. Start the $D$ side
with all vertices off that set, together with $o$. In particular,
all $D$-protected vertices start on the $D$ side. Count neighbors
on each side in its induced graph. While a nonempty set $X$
of unmarked vertices on the $D$ side has at most two external
neighbors there, transfer $X$ to the $E$ side.

No transfer can move a $D$-protected vertex. At a proposed
transfer, the intersection of $X$ with the $D$-protected set
would be an unmarked set in the protected graph. If nonempty it
would have at least three neighbors in that graph outside the
intersection. All three would be outside $X$ and on the $D$ side,
contradicting the transfer rule. In particular each transferred
vertex is strict in $H$, since every boundary vertex is a mark.

On $E$ we maintain the condition that every nonempty unmarked
set has at least three external neighbors on its side. It holds
initially in the protected graph. Let $Y$ be a nonempty unmarked
set on the enlarged $E$ side after a transfer of $X$. If $Y$
contains old $E$ vertices, its intersection with the old $E$
side has three neighbors there outside $Y$, by the invariant.
Otherwise $Y\subseteq X$ and all its vertices are strict in
$H$. It has at least five external neighbors in $H$. A neighbor
of $Y$ missing from the enlarged $E$ side lies on $D$ and outside
$X$, so it is one of at most two external neighbors of $X$ on the
old $D$ side. At least three external neighbors of $Y$ therefore
lie on the enlarged $E$ side.

The procedure terminates, since at least one vertex changes sides
at every step and can move only toward $E$. The stopping condition
gives the same three-neighbor property on $D$. This argument
applies to every order of legal transfers.

\emph{The induced disks.}
Each final induced graph is $2$-connected. It has at least three
vertices because its prescribed path has at least two edges.
After deleting at most one vertex, the surviving protected graph
is connected and nonempty. Any component disjoint from it would
consist of unmarked vertices and have at most one external
neighbor in the assigned graph before the deletion. This would
contradict the three-neighbor property.

To identify the outer faces, cap $H$ by coning its boundary to an
auxiliary vertex $\omega$. Consider the induced graph on the
final $D$ side in this auxiliary sphere triangulation. The vertices
it omits are $\omega$ and the final $E$ side minus $o$. The
latter is connected by $2$-connectivity and contains an exclusive
boundary mark adjacent to $\omega$. The omitted vertices and
the edges joining them thus lie in a single face of the $D$
graph, the face containing $\omega$. Every other face contains
no omitted vertex. It also contains no missing edge of the
auxiliary triangulation between assigned vertices, since the
$D$ graph is induced. Each such face is consequently a triangle
of the auxiliary triangulation. It belongs to $H$, since every
cap triangle contains the omitted vertex $\omega$.

The face containing $\omega$ has a simple boundary cycle by
$2$-connectivity. The closed disk on the other side of that cycle
consists of the triangular faces just identified, and its graph
is the entire assigned graph. Each edge of $D$ belongs to this
boundary cycle, because the cap triangle at that edge lies in
the face containing $\omega$. Thus $D$ occupies one boundary
arc and the complementary arc is $V$. The same argument gives
the $E$ subdisk and $U$.

\emph{Induced free paths and the middle polygon.}
An edge of $H$ between nonconsecutive vertices of $V$ would be
in the induced $D$ graph. It would cut off a subdisk bounded by
that edge and the intervening subpath of $V$. All vertices of
that subdisk except the two chord endpoints are unmarked,
since the prescribed path is on the other boundary arc. The
set is nonempty and can have only the two chord endpoints as
external neighbors in the assigned graph. This contradicts the
three-neighbor property, proving that $V$ is induced in $H$.
The same proof applies to $U$.

The interior vertices of $V$ and $U$ are strict in $H$: every
boundary vertex is a mark, and a free path meets its own
prescribed path only at its endpoints. Also, $V$ and $U$ meet
only at $o$. Together with $de$ they form a simple cycle.
This cycle bounds the part of $H$ between the two assigned
disks, since each free path cuts off its corresponding
prescribed boundary arc. The union of the two assigned disks
contains every vertex of $H$, so every vertex of the middle
polygon lies on the cycle. Its triangulation is precisely the
set of faces left over from the two disks.
\end{proof}

\subsection{Control of the new boundary paths}

A \emph{contact} of a vertex with a path is a neighbor of that vertex
on the path. A path in a disk is \emph{clean} if every strict vertex
of the disk has at most two contacts on the path, and any two are
consecutive along it. A vertex of $G$ outside the disk that is
adjacent in $G$ to every vertex of the path is a \emph{supporting
vertex} for the path.

\begin{lemma}[Cleanliness with an external supporting vertex]\label{lem:clean}
An induced path in a subdisk of $H$ is clean in that subdisk
if it has a supporting vertex in $G$.
\end{lemma}
\begin{proof}
Let $v$ support the path. If a strict vertex $y$ of the subdisk
has contacts at two nonconsecutive path vertices $r,s$, then
$r,y,s,v$ is a four-cycle in $G$. Its chord $yv$ is absent
by the full-star property of $y$. Its chord $rs$ is also absent
in $G$. Such a chord would make $rys$ a facial triangle, and the
full-star property would put that face and its edge $rs$ in the
subdisk, contrary to inducedness. An induced four-cycle is
impossible. Thus no two contacts can be nonconsecutive. Any
three distinct contacts would include a nonconsecutive pair.
\end{proof}

An interval of the cyclic link of $v$ in $G$ is an induced path
in $G$ if it omits at least one neighbor of $v$. Indeed an edge
between two neighbors of $v$ gives a facial triangle with $v$,
so those neighbors are consecutive in the cyclic link. Omitting
a neighbor prevents the ends of the interval from being joined
by a closing edge of the link. In a disk that contains this
path and omits $v$, the removed vertex supports the path.
The link walks in Section~\ref{sec:predecessor} use this fact.

Cleanliness also passes to contiguous subpaths in smaller
subdisks. A strict vertex of the smaller disk has its full star
there, so it was strict in the larger disk. Restricting the path
keeps the contact condition.

\begin{lemma}[Supporting vertices of the free path]\label{lem:support}
Use a partition obtained by the transfers of
Lemma~\ref{lem:partition}. A subpath of $U$ all of whose internal
vertices arrived by transfer is the union of at most two subpaths,
each supported by a vertex on $V$ other than $o$. If there are
two, they meet only at their common endpoint. Each subpath is
clean in the $E$ subdisk.
\end{lemma}
\begin{proof}
Write $U=(u_0,\ldots,u_m)$ with $u_0=o$. For $0\leq i<m$,
let $s_i$ be the third vertex of the middle face incident with
$u_i u_{i+1}$. It lies on $V$ other than $o$, since a third
vertex on $U$ would give a chord of the induced path $U$.
Call $s_i$ the \emph{support} of this edge.
The supports progress in weak order along $V$ from $o$ to $d$.
Indeed, if $i<j$ but $s_j$ precedes $s_i$, the edges
$u_i s_i$ and $u_{j+1}s_j$ have four distinct endpoints in
alternating order on the boundary of the middle polygon.
These edges would cross.

Suppose the support changes at two internal vertices $u_i,u_j$,
with $i<j$, of a subpath whose internal vertices were all
transferred. The segment $(u_i,\ldots,u_j)$ consists entirely of
transferred vertices. Choose a maximal consecutive run in that
segment of vertices with the earliest transfer time in the
segment. All vertices in the run belong to a single transfer
set $X$. Any neighbor immediately before or after the run in the
segment was transferred later, so at that step it was still on
$D$ and outside $X$. Each support adjacent to the run also
belongs to the final $D$ side other than $o$, and thus was on
$D$ and outside $X$ at that step.

Each of the following counts gives external neighbors of
$X$ on the old $D$ side.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Endpoints of the segment in the run & Later neighbors & Distinct supports\\
\midrule
Neither & $2$ & at least $1$\\
Exactly one & $1$ & at least $2$\\
Both & $0$ & at least $3$\\
\bottomrule
\end{tabular}
\end{center}
Every vertex of the run has a support from an incident edge of
$U$. A run containing just one of $u_i,u_j$ has two distinct
supports from the edges meeting that vertex. A run containing
both has at least three distinct supports, since the two changes
are strict increases in the support order. The later neighbors
are distinct vertices on $U$, and the supports lie on $V$ away
from $o$, so the two counts do not overlap. Thus the run gives
at least three external neighbors of $X$ in each case, contrary
to the transfer rule.

There is at most one support change. Split the subpath at the
change when present. Every subpath with an edge then has a
constant edge support, adjacent to all its vertices. For a single
vertex, take the support of any incident edge of $U$. These
supports lie outside the $E$ subdisk because $U$ and $V$ are on
opposite assigned sides and the supports are different from $o$.
The inducedness of $U$ and Lemma~\ref{lem:clean} give cleanliness.
\end{proof}

In Figure~\ref{fig:partition-guide}, the support changes from $v$
on $ou$ to $d$ on $ue$. This change occurs at $u$, which is
initially protected on the $E$ side by its edge to $c$.

\paragraph{A prescribed path of length one.}
Suppose $D$ is the single edge $od$ and $E$ has at least two
edges, with $de$ still the only edge between the two paths away
from $o$. The link of $d$ in $H$ is a simple path from $o$ to $e$.
Any internal link vertex is strict in $H$, since a further
boundary neighbor of $d$ would belong to $E$ and give a forbidden
edge. The link and $E$ therefore form a simple cycle. The fan
of $d$ consists of its incident faces, bounded by $od$, $de$,
and the link. Removing those faces and the edges at $d$ leaves
the disk bounded by the link and $E$. The link belongs to
the remaining disk even when it is the edge $oe$.

The link is induced in this disk. A chord between nonconsecutive
link vertices would form a three-cycle with $d$ in $H$. This
cycle must bound a face in $H$. The complement of $H$ is
connected, so one side of the cycle contains the vertex of $G$
outside $H$. The other side must be the face.
Its incident pair at $d$ would then be consecutive in the link,
a contradiction. The vertex $d$ supplies external support, so
the link is clean by Lemma~\ref{lem:clean}. The same reasoning
applies with the prescribed paths interchanged. If both have
one edge, the boundary is triangular, and the vertex outside
$H$ forces $H$ to be the single face on its side. The shorter
fan starting at $K$ in Section~\ref{sec:one-side} uses the same
link argument.

\paragraph{Inheritance under a partition.}
Suppose the $E$ subdisk uses $U$ and a subpath $Q$ of $E$ as
its two paths to a common tip. If each initially protected
internal vertex of $U$ has a contact on $Q$ before the tip,
it is a cross-edge endpoint in the child
(Section~\ref{sec:relative}). The child contains that edge
by inducedness. Thus each $U$ interval between crossings and
the terminal $U$ tail have only transferred internal vertices.
Lemma~\ref{lem:support} gives at most two clean subpaths per
interval, and cleanliness passes to the corresponding subdisk.

This applies to the recipient wings of Section~\ref{sec:wings}
and the ordinary terminal partition of Section~\ref{sec:terminal}.
Section~\ref{sec:blocker} treats the modified path used when the
tip is internal to the prescribed partition path. Donor wings
inherit the clean blocks of the old contour by restriction.

\section{The extension theorem and crossing cells}\label{sec:relative}

\subsection{Statement of the extension theorem}

The target disk records the faces to be drawn. The current
straight-line subdivision supplies the positions of the labels
already placed. When a side of the active triangle represents a
path with internal vertices, that side is temporary until the
path has been developed.

A \emph{task} consists of a target disk as in Section~\ref{sec:partition}
and an empty positive paid triangle $pqz$ in the current finite
subdivision. The target boundary consists, in order, of the base
edge $pq$, an induced path $Q$ from $q$ to $z$, and the reverse of
an induced path $P$ from $p$ to $z$. The order agrees with the
orientation of $pqz$. The paths meet only at their common tip $z$.
Only the three corners of the triangle have positions among the
target labels. The base $pq$ is retained.

A path with an internal vertex develops into a receiving polygon
on the other side of its chord in $pqz$. The receiver is a convex
cyclic cell with all chords paid, as in Section~\ref{sec:reserve}.
The \emph{reserved arc} is the arc between the endpoints of the
side on the active triangle's side of the chord. Its interior
contains no current receiver vertex. We place the trace vertices
in order on this arc by adding ears inside the active triangle
and its descendants. Any simultaneous reservations on a single
receiver have disjoint arc interiors. These reservations belong
to the cells, so receivers on the same circle still have separate
reservations. To \emph{retain} an edge is to use it as a fixed
boundary between portions of the drawing. A path with one edge
retains that edge and has outside charge zero.

Assume that the placed labels satisfy the exclusions of
Lemma~\ref{lem:placements}. Write $a,b$ for the outside charges on
$pz,qz$, and $B_p=\angle qpz$, $B_q=\angle pqz$. The reserve
conditions for the initial triangle are
\begin{equation}\label{eq:task}
                 a+B_q<\pi,\qquad b+B_p<\pi,\qquad a+b<\pi .
\end{equation}
Indeed, the two inequalities involving $B_p,B_q$ give positive
slack on the corresponding sides, and the retained base has
positive slack. The total outside contribution is $a+b$, so
Lemma~\ref{lem:reserve-tests} gives feasible shares.

A \emph{cross edge} joins $P-\{z\}$ to $Q-\{z\}$ in the target
disk. Read both paths toward $z$. Ordering the cross edges by
their $P$ endpoints, and breaking ties by their $Q$ endpoints,
orders the edges weakly increasingly along both paths. An inversion
of the two endpoint orders would give alternating endpoints on the
boundary. The order starts at $pq$. Consecutive cross edges and
the corresponding intervals of $P,Q$ bound a \emph{crossing cell}.
When the edges share an endpoint, its path interval is a single
vertex, called the stationary side. The final cross edge and the
two tails to $z$ bound the \emph{terminal disk}. We call the
two path intervals of each piece its \emph{contours}. Each piece
includes its boundary edges.

\paragraph{The controlled path.}
In each crossing cell, the $P$ interval must be the union of at
most two clean subpaths, meeting at a common endpoint when there
are two. In the terminal disk, the same condition is imposed on
the $P$ tail with its last edge and $z$ removed. A vertex or an
empty interval imposes no contact condition. Cleanliness, as
defined in Section~\ref{sec:partition}, is tested at the strict
vertices of the piece. The path $Q$ has no contact restriction.

\Needspace{9\baselineskip}
\begin{theorem}[Triangular extension]\label{th:extension}
Every task with these data has a paid drawing of the prescribed
oriented disk, fixing the old positions and preserving the relative
exclusions. Its developing paths return exactly their prescribed
labels in order on the reserved arcs. Each receiver given as input
to the task is still a single cyclic cell with all chords paid. Its
original polygon remains inside that cell. Each used side is replaced
by its returned trace, and every other side stays fixed. The drawing
changes the subdivision only in the active triangle and its receivers.
For a task with one developing side, the same conclusion holds without
a clean-block condition.
\end{theorem}

\paragraph{Case map for the proof.}
\begin{itemize}[leftmargin=*]
\item \emph{At most one developing side.} With neither side
developing, draw the single face. With one developing side,
cut off the fan and apply induction as in Section~\ref{sec:one-side}.
\item \emph{Two developing sides before the tip.} Prepare the
cells in Section~\ref{sec:predecessor}. If the next cross edge
shares a base endpoint, a single advance cuts off a one-sided
sector. If both endpoints advance, the placement in
Section~\ref{sec:crossing} sets up the two end partitions of
Section~\ref{sec:wings}. In either case the next cross edge
becomes the base for the remaining tails.
\item \emph{At the tip.} With both sides still developing,
use the ordinary cut of Section~\ref{sec:terminal} unless
preparation retained the following joint $B$. In that case use
the special cut of Section~\ref{sec:blocker}, which fills a
detached sector after its last corner is placed.
\end{itemize}

\paragraph{What a task takes and returns.}
Table~\ref{tab:extension-data} summarizes the data to check
when applying Theorem~\ref{th:extension}. In the child-task
tables below, a path followed by a triangle or an old receiver
is assigned to the arc across the corresponding side of the
child triangle. Any listed path of one edge is simply retained,
with outside charge zero.

\begin{table}[!htbp]
\centering
\small
\caption{Inputs and output of the triangular extension theorem.}
\label{tab:extension-data}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
\textbf{Data} & \textbf{What to check}\\
\midrule
Fixed drawing &
An empty positive paid triangle $pqz$, with $pq$ retained.
Only $p,q,z$ are placed among the target labels. The placed
points satisfy the relative exclusions.\\
Target disk &
A face disk in a $5$-connected sphere triangulation with at
least one sphere vertex outside the disk. Its boundary is $pq$ followed by $Q$
and the reverse of $P$, in the prescribed orientation. The paths $P,Q$
are induced and meet only at $z$.\\
Receivers and reserves &
On each developing side, a cyclic receiver with all chords
paid, and an available arc. Reserved arc interiors are disjoint on a shared receiver.
The charges satisfy \eqref{eq:task}.\\
Boundary control &
At most two clean subpaths of $P$ in each crossing cell.
For the terminal test omit the last edge and $z$.
With one developing side the clean-block condition is unnecessary.\\
\midrule
Returned drawing &
The prescribed oriented disk with paid edges and traces in order.
The input receivers remain single cyclic cells, with only the
assigned sides replaced by traces. Old positions and exclusions
are preserved.\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Checks at a recursive handoff.}
Each construction identifies the placed labels in its child tasks,
the available arcs, the reserves and boundary control, and the order
in which the drawings are joined. The tables identify a vertex
omitted by each child for descent. If a calculation assigns a
receiver angle to a side that turns out to be a single retained edge,
its actual outside contribution is zero and all reserve inequalities
remain valid.

\Needspace{8\baselineskip}
\begin{lemma}[Shared receivers]\label{lem:shared-receiver}
Let $R_0$ be a receiving polygon on a circle $\Gamma$. Direct
its boundary sides in cyclic order. A split inserts a fresh
vertex $t$ on the reserved arc of a current side $IJ$, inside
the active triangle across $IJ$, paying all current receiver
vertices. Deferring a target face $ItJ$ replaces $IJ$ by its
other sides $It,tJ$. Its two subintervals may be refined by
further deferrals. After restoring those further deferrals,
the required returns on the two subintervals are the single
edges $It$ and $tJ$. Restore $ItJ$ only after both edges have
returned and all work within the $IJ$ interval is complete.
The interval must lie in the closure of one reserved arc of $R_0$.

Splitting adds the ear $ItJ$ to the receiver, and restoration
cuts it off by the paid chord $IJ$. In each case the remaining
receiver is a single cyclic cell on $\Gamma$ containing $R_0$,
with all chords paid. Every side whose open arc has interior
disjoint from the interval being changed stays fixed with the
same charge. Any reservation on it keeps its arc. The two
subintervals of a deferred face may return from different tasks.
Restoring descendants before their parents recovers the
prescribed boundary trace.

Once all its reservations are complete, a receiver can be
dissected by paid chords into any prescribed triangulation of
its boundary polygon.
\end{lemma}

\begin{proof}
The receiver is the convex hull of its current vertices in
their cyclic order. In a split, $t$ lies between consecutive
vertices $I,J$ on $\Gamma$. Replacing the boundary side $IJ$
by $It,tJ$ adds exactly the triangle $ItJ$, which lies in the
adjacent active triangle. The resulting hull contains the old
one, and its new chords are paid by the hypothesis on $t$.

A deferral subdivides an interval into two. Over each original
boundary edge the repeated deferrals therefore form an ordered
tree of intervals. After the two subintervals of $ItJ$ have
returned and their descendants have been restored, the boundary
on the interval is exactly $I,t,J$. The paid chord $IJ$ cuts
off just that ear, leaving the convex hull of the other vertices.
The label $t$ remains placed in the restored face. It is internal
to an original reserved arc of $R_0$, so the remaining hull
still contains $R_0$. This argument uses the two returned sides
regardless of which tasks drew them. Applying it from the leaves
of each tree toward its root recovers the prescribed trace.

Each operation changes the cyclic boundary only within the
interval it uses. An arc with disjoint interior remains the
empty arc of the same side, even when it shares an endpoint
with the interval being changed. By the inscribed angle theorem,
the charge on a side is half the angular length of its empty
arc. Hence the charge is unchanged on every such side.

\Needspace{5\baselineskip}
For the final dissection, the diagonals of the prescribed
triangulation have nonalternating endpoints in the boundary
order. Their straight chords in the strictly convex cell are
paid and have disjoint interiors. They cut the cell into the
prescribed faces with their induced orientations.
\end{proof}

\paragraph{Induction and the state of the receivers.}
We induct on the number of target vertices, including the assertion
about each input receiver. A smaller task returns its trace in a
single paid cell. Lemma~\ref{lem:shared-receiver} keeps the other
reservations available in that cell. The next task uses the
enlarged receiver and preserves the exclusions relative to all
then-placed labels. Final dissections take place only in receivers
created inside the task, after their traces have returned.

When neither side develops, the target boundary is a triangle.
Since there is a vertex outside the disk, faciality makes the
disk a single face. With two developing sides, apply
Lemma~\ref{lem:prepare-cells} before placing new vertices, then
sweep the prepared pieces from $pq$ toward $z$ within the same
task. Induction is used on the smaller disks cut off during the
sweep or at the terminal disk.

\subsection{One-sided sectors}\label{sec:one-side}

Suppose $P$ develops and $pq,qz$ are retained. In order from $p$
to $z$, expose each internal contact of $q$ on $P$ by splitting
the remaining side toward $z$ from $q$. Retain the exposed
spoke at each split. The spokes separate the target disk into
sectors with at most one developing side, and $q$ has no further
contact in the interior of any sector's contour. The reserve
conditions hold in every sector by Lemma~\ref{lem:reserve}.
Interchanging the two sides handles a task with only $Q$ developing.

For one such sector reuse the names $p,q,z$. If its contour $P$
has one edge, the sector is a single face. Otherwise the support
$K$ of $pq$ is strict. A third vertex on the open $P$ path would
be a further contact of $q$, and a third vertex at $z$ would
require the chord $pz$ of $P$. Choose $K$ freely near $q$ inside
$pqz$, paying $p,q,z$. The strict margin $a+B_q<\pi$ puts $q$
outside the disk of the receiver across $pz$, so an open slot
near $q$ puts $K$ outside it as well.

Keep the face $pqK$ and set aside the rest of the target fan of
$q$, from $K$ to $z$.
The remaining disk has boundary $pK$, the link from $K$ to $z$,
and the reverse of the old $P$ path. Indeed the full link of $q$
in the sector runs from $p$ through $K$ to $z$ and has no other
$P$ vertex before $z$. The link from $K$ to $z$ is induced and
clean, by Lemma~\ref{lem:clean} and the link argument following
it, with $q$ outside and its neighbor $p$ omitted.

In the triangle $pKz$ retain $pK$ and develop that link on the
circle of $Kqz$. Use $c=\angle Kqz$ as an upper bound for its
charge, which is zero if the link consists of the retained edge
$Kz$. The old receiver is unchanged. The reserve tests are
\[
       a+\angle pKz<\pi,\qquad a+c\le a+B_q<\pi,\qquad
       \angle Kpz+c\le B_p+B_q<\pi .
\]
The first follows from the exteriority of $K$, and the others
from $c\leq B_q$ and $\angle Kpz\leq B_p$.

\paragraph{Handoff after removing the fan.}
Only $p,K,z$ are placed in the child. It uses the old $P$ arc
across $pz$ and, if the link develops, the arc across $Kz$ in
$Kqz$. The inequalities above give the reserves. Control the
clean link from $K$ to $z$, interchanging the side names in
the child. By Lemma~\ref{lem:shared-receiver}, earlier sectors
leave the later subarcs on the old receiver available. Once
the link returns, draw the removed fan by paid chords in
$Kqz$. The fan and the retained face $pqK$ complete the sector
together with the child drawing.

\subsection{Preparing consecutive crossing cells}\label{sec:predecessor}

Preparation uses the embedded target before any new positions
are chosen. In a crossing cell put $P^*=P$ for the local
contour $P$. In a terminal disk delete its last edge and the
tip $z$ to obtain $P^*$. A \emph{full joint} is a strict vertex
with a contact on each contour, with the common tip excluded
from both contact tests. All other contour endpoints count.
A full joint is \emph{listed} if it has a contact at an internal
vertex of $P$ in the current piece.

\begin{samepage}
\begin{lemma}[Link walk in either direction]\label{lem:link-walk}
In a crossing cell or terminal disk, read $P$ in either direction.
Let $J$ be a full joint whose sole contact on $P$ is an internal
vertex $w$, with predecessor $d$ and successor $e$ in that order.
Assume that the initial portion of $P$ through $w$, omitting
the tip $z$ in a terminal disk, is clean. Read the link of $w$
inside the piece from $d$ toward $e$, and stop at $J$, obtaining
$(d,t_1,\ldots,t_m)$ with $t_m=J$.

Put $t_0=d$. The faces $t_{i-1}wt_i$ can be deferred in order
of increasing $i$ to replace $dw$ by $(d,t_1,\ldots,t_m,w)$.
The only obstruction occurs when the piece is terminal, $z$
precedes $d$ in the chosen order, and a walked vertex before
$J$ sees $z$.
\end{lemma}
\end{samepage}

\begin{proof}
The link of $w$ inside the piece is a path with ends $d,e$.
Each $t_i$ is strict in the piece. By inducedness of $P$, its
only vertices in the link are $d,e$. Any other boundary vertex
in the link would give a cross edge at the internal vertex $w$.
If a chord joins nonconsecutive vertices of $(d,t_1,\ldots,t_m)$,
it forms a triangle with $w$ and at least one strict $t_i$.
Faciality and the full-star property would make its endpoints
consecutive in the link. Thus this link interval is induced.

No $t_i$ sees an old $P$ vertex after $w$. For $t_m=J$ this
is the sole-contact hypothesis. For $i<m$, an edge to such a
vertex $c$ would make $(w,t_i,c)$ a separator. On its side
bounded by the $P$ interval from $w$ to $c$ lies the spoke $wJ$,
since $J$ follows $t_i$ and precedes $e$ in the link at $w$.
The side has no opposite-contour vertex other than possibly the
common tip $c=z$. This would separate $J$ from its contact on
the opposite contour before the tip.

By cleanliness, an old contact before $w$ other than the exempt
tip must be $d$. The induced link interval allows that contact
only for $t_1$, a conclusion that also applies if $d=z$.
Consequently each walked vertex, at the time it is exposed,
has just the two contacts at the ends of the current edge at
$w$, except for a possible contact with $z$ preceding $d$.
Such an extra contact makes a chord when that vertex is exposed.
In its absence, replacing the current edge by the other two
sides cuts off the face and leaves a disk. Its third vertex is
strict until that step, and the new contour is induced because
that vertex has exactly the two required contacts.
\end{proof}

\begin{samepage}
\begin{lemma}[Preparation of the cells]\label{lem:prepare-cells}
Consider a crossing cell or terminal disk of a triangular task,
with the prescribed clean blocks on $P^*$. One can defer
triangles along $P$, replacing each exposed edge by the other
two edges of its deferred triangle, and cut at the resulting
cross edges so that
each piece is ready for one of the following constructions.
\begin{enumerate}
\item A stationary crossing cell or a terminal disk with at most one
developing side needs no preparation. A single advance turns a
stationary cell into a one-sided task. A terminal disk with no
developing side is a face.
\item An ordinary piece handled by the two-sided construction
has at most one listed joint. If the preparation selected a
joint $A$, then $A$ is that joint in the middle piece.
\item A special terminal piece has a selected listed joint $A$
and a retained following listed joint $B$. There is no listed
joint before $A$ or between $A$ and $B$, and later listed
joints are allowed. Put $u$ equal to the first $P$ contact of
$B$. If $B$ sees $z$, set $T=B$. Otherwise $u$ is the only
$P$ contact of $B$, its successor precedes $z$, and $T$ is
the first strict neighbor of $z$ in the link of $u$ from $B$
toward that successor. The edges $uT,Tz$ lie in the terminal disk.
\end{enumerate}
Relative to the piece in which $A$ is selected, its open old
$P$ contacts remain internal in the middle piece, and the only
possible new edges of that piece's $P$ contour are its first
and last. Each outer piece requiring further preparation
inherits the clean-block condition and has fewer strict vertices
than the piece that was cut. Once the replacement traces are
drawn in order on their reserved arcs, the original chords
restore the deferred faces in reverse order.
\end{lemma}
\end{samepage}

\begin{proof}
A stationary cell already has just one contour to develop.
A terminal disk with at most one developing side is handled
as in Section~\ref{sec:one-side}, or is a single face if neither
side develops. In the remaining cases the piece has only its
entry and exit cross edges, or just the entry edge in the
terminal case.

\paragraph{Order of the joints.}
One contact on each contour, joined through the joint, gives
a two-edge arc across the disk. The arc separates the entry
edge from the exit edge, or from the tip in the terminal case,
allowing an endpoint of an end edge to lie on the arc.
Together with the boundary toward the entry, it bounds an
entry subdisk.

Changing one contact at a joint changes its entry subdisk by the
sector bounded by the two spokes to that contour and the interval
between their endpoints. No different full joint is inside this
sector, since its edge to the opposite contour would have to
cross one of the spokes. Thus the side of a separator on which a
different full joint lies is independent of the contacts used.
The separators through distinct joints have disjoint interiors.
Their entry disks are nested, even if their boundary endpoints
coincide on one or both contours. This gives an order from entry
to exit. Because the order is independent of the chosen contacts,
every contact of an earlier joint weakly precedes every contact
of a later one on each contour. Indeed, the intersection of each
entry disk with a contour is its initial interval up to the
chosen contact. A separator through an intervening joint rules
out an edge between the two joints on opposite sides. In a
terminal disk, any later separator keeps an earlier joint away
from $z$, so only the last full joint can see the tip.

List the joints that have an open $P$ contact in this order
as $J_1,\ldots,J_k$. If $k=0$, the piece is already ordinary.
Otherwise choose $A=J_h$ so that all $P^*$ contacts of earlier
listed joints belong to the first clean block and all those of
later listed joints belong to the second.
If the two blocks meet at a vertex $b_0$, choose the first listed
joint whose last contact on $P^*$ follows $b_0$. Its predecessors
have all their contacts at or before $b_0$, and its successors
have all their contacts beyond $b_0$ by the order just proved.
If no such joint exists, choose the last listed joint. With one
clean block choose the first listed joint and use the block for
all later joints.

\subsubsection{The neighboring joints and the tip exception}\label{sec:successor}

For the preceding joint $F=J_{h-1}$ read $P$ from entry
toward exit, and for the following joint $B=J_{h+1}$ use the
reverse order. Omit the corresponding move if the joint is
absent. In a terminal disk $F$ misses $z$ by the separator
through $A$. If $B$ sees $z$, retain it, let $u$ be its first
$P$ contact in the original order, and set $T=B$.

For a joint with no tip contact, two contacts on $P$ are
consecutive in its clean block. The triangle with those
contacts is the face at their edge, by faciality and the full
star of the joint. Deferring that face leaves a disk with an
induced contour because these are the joint's only contacts
on $P$. If a listed joint has a single contact $w$, then $w$
is internal. In each chosen order the initial portion through $w$
lies in the corresponding clean block after omitting the tip.
Apply Lemma~\ref{lem:link-walk}. Figure~\ref{fig:link-walk}
shows the walk toward $F$.

The only remaining obstruction is for a terminal $B$ with sole
contact $u$. In the reverse order the tip must precede the
starting neighbor of $u$. In the original order this means the
successor of $u$ precedes $z$. If the open link interval from
$B$ toward that successor contains a strict neighbor of $z$,
retain $B$ and take $T$ to be the first such neighbor met from
$B$. This gives the actual edges $uT,Tz$ for
Section~\ref{sec:blocker}. Otherwise the walk toward $B$ is legal.
In the original order a following string begins with $B$, just
as a preceding string ends with $F$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.86cm,y=.86cm,line cap=round,line join=round]
\begin{scope}
 \coordinate (d) at (.10,.42);
 \coordinate (w) at (3.71,.42);
 \coordinate (t1) at (.77,1.59);
 \coordinate (t2) at (1.95,2.20);
 \coordinate (F) at (3.13,1.71);
 \fill[sea!12] (d)--(t1)--(t2)--(F)--(w)--cycle;
 \draw[ink,thick] (d)--(w) (d)--(t1)--(t2)--(F)--(w);
 \draw[ink,thin] (w)--(t1) (w)--(t2);
 \vertex{d}{left}\vertex{w}{right}\vertex{F}{above right}
 \fill[ink] (t1) circle (1.55pt) node[above left,font=\small] {$T_1$};
 \fill[ink] (t2) circle (1.55pt) node[above,font=\small] {$T_2$};
 \node[ink,font=\small] at (1.9,-.71) {Link at $w$ in the target};
\end{scope}
\begin{scope}[xshift=4.22cm]
 \coordinate (d) at (.10,.42);
 \coordinate (w) at (3.71,.42);
 \coordinate (t1) at (.77,1.59);
 \coordinate (t2) at (1.95,2.20);
 \coordinate (F) at (3.13,1.71);
 \coordinate (v) at (3.94,2.76);
 \draw[ink!30,thin,densely dotted] (d)--(w) (t1)--(w) (t2)--(w);
 \draw[MidnightBlue,very thick] (d)--(t1)--(t2)--(F)--(w);
 \draw[sea,thick] (1.58,2.92)--(v)--(4.23,2.63);
 \draw[rust,thick,dashed] (F)--(v);
 \vertex{d}{left}\vertex{w}{right}\vertex{F}{above left}\vertex{v}{above}
 \fill[ink] (t1) circle (1.55pt) node[above left,font=\small] {$T_1$};
 \fill[ink] (t2) circle (1.55pt) node[above,font=\small] {$T_2$};
 \node[sea,font=\small] at (1.30,2.94) {$Q$};
 \node[ink,font=\small] at (2,-.71) {New trace and a cross edge};
\end{scope}
\begin{scope}[xshift=8.46cm]
 \coordinate (c) at (1.95,.65);
 \foreach \name/\a in {d/180,t1/148,t2/110,F/63,w/0,S/323,R/218}
   {\path (c) ++(\a:1.83) coordinate(\name);}
 \fill[sea!12] (d)--(t1)--(t2)--(F)--(w)--(S)--(R)--cycle;
 \draw[MidnightBlue,very thick] (d)--(t1)--(t2)--(F)--(w);
 \draw[ink,thick] (w)--(S)--(R)--(d);
 \draw[rust,dashed,thick] (t2)--(w) (t1)--(w) (d)--(w);
 \vertex{d}{left}\vertex{w}{right}\vertex{F}{above right}
 \fill[ink] (t1) circle (1.55pt) node[above left,font=\small] {$T_1$};
 \fill[ink] (t2) circle (1.55pt) node[above,font=\small] {$T_2$};
 \node[ink,font=\small] at (1.95,-.71) {Restoring paid chords};
\end{scope}
\end{tikzpicture}
\caption{A walk from $d$ to $F$ in the link of $w$. Left: defer the
faces $dwT_1$, $T_1wT_2$, and $T_2wF$ in that order. Middle: the solid
path replaces $dw$ in the target. The dashed edge $Fv$ to the
last opposite contact of $F$ is one of the new cuts. Right: after the trace has been
drawn on the receiver, insert $T_2w$, then $T_1w$, then $dw$.
Each chord restores one deferred face.}
\label{fig:link-walk}
\end{figure}

When both moves are made, they occupy opposite sides of a
separator through $A$. Its $P$ endpoint is at or after the last
$P$ contact of $F$ and at or before the first $P$ contact of $B$,
by the order of contacts. A pivot distinct from this endpoint is
on the appropriate side of the separator. At an equal pivot the
spokes have the order of the corresponding separators.
The walk toward $F$ ends before the spoke to $A$,
and the walk toward $B$ ends before that spoke when read in the
reverse order. A single deferred face lies on the side of its
strict vertex. An edge between two strict labels exposed by
opposite moves would therefore cross the separator, so exposing
one move creates no extra contour contacts for the other.

\paragraph{Cut along all new cross edges.}
After any deferrals, cut at every current cross edge. If the
preceding move was used, the last cross edge from its string
is the edge from $F$ to its last opposite contact. This
follows from noncrossing of the cross edges and from $F$ being
last in that string. Likewise the first cross edge from a
following string uses the first opposite contact of $B$.
These cuts isolate the middle piece containing $A$. A cut
is absent at an end where no move was made.

On the entry side of the cut through $F$, the old portion of
$P$ is a subpath of the first clean block. Its only possible
addition is an interval of the new string, attached at the old
predecessor or at the first endpoint of the deferred face.
Between two cuts on the string there is just a string interval.
A single deferral contributes at most one edge to any such
piece. In the walk case the pivot is beyond the cut through
$F$, outside all these outer pieces. It supports the string
interval, which is induced, so Lemma~\ref{lem:clean} gives
a clean block. The exit side has the reflected description
with the second clean block. In a terminal piece on that side
the final edge and $z$ are still exempt from the control test.
The old and new blocks, when both occur, meet at the attachment.

Every outer piece has fewer strict vertices than the piece
before the deferrals. At least one strict vertex moved onto
the contour of the recut disk, and cutting along edges joining
boundary vertices creates no new strict vertex. Apply preparation
by induction to each outer piece that needs it.

The cuts that separated the original pieces remain edges throughout
preparation. A vertex moved onto $P$ was strict in the piece in
which it was moved, so its whole star lay there. Its edges to old
contour vertices and the cross edges it creates are exactly those
tested in that piece. Two vertices newly exposed in different
pieces cannot be adjacent, since their edge would have to cross a
cut between the pieces. The prepared contours therefore assemble
in order along the old cuts, with no extra contour chords or cross
edges between pieces. This also applies at each recursive recut.

In the middle piece the only possible new $P$ edges are the
first edge from $F$ to its last old $P$ contact and the last
edge from the first old $P$ contact of a deferred $B$ to $B$.
In particular all internal old $P$ contacts of $A$ remain
internal. Its $Q$ contacts lie in the retained interval by
contact order, with equality at the ends allowed. The new cut
through $F$ comes from the old separator using the last $P$ and
$Q$ contacts of $F$, with its $P$ spoke now on the contour.
The first cut through a deferred $B$ has the reflected
description. Thus $A$ remains strict, and the earlier listed
joints before $F$ and later listed joints after a deferred $B$
lie beyond the respective cuts.

If the $Q$ interval is a single vertex, the piece is stationary.
In the ordinary two-sided case $A$ is the only remaining listed
joint. A new $P$ endpoint cannot make another joint listed.
If $B$ was retained, there is no listed joint before $A$ or
between $A$ and $B$, and later listed joints are allowed. The
preceding move stays on the entry side of a separator through
$A$, so it leaves $B$ and its link interval toward $T$ in the
middle piece.

Record each deferral as a replacement $IJ\mapsto(It,tJ)$.
Later deferrals refine these intervals or act on disjoint ones.
Lemma~\ref{lem:shared-receiver} restores the faces from the
recorded replacements, including when the two subintervals
return from different pieces. Section~\ref{sec:descent} gives
the order of restoration in the sweep.
\end{proof}

\subsection{The geometry of a double advance}\label{sec:crossing}

Consider the next cross edge $uv$ from the current triangle
$pqz$. If $v=q$, use the reserve split $[pz;q;u]$ and retain
$uq$. The case $u=p$ follows by reflection.

\paragraph{Handoff after a single advance.}
Only the corners are placed in each of $pqu,uqz$. The cut at
$uq$ gives the boundary orders of these triangles, and the split
preserves the reserves. The suffix keeps the original controlled
contour and the prepared pieces. Complete the one-sided sector
on the earlier subarc in Table~\ref{tab:advance-tasks}.
Lemma~\ref{lem:shared-receiver} preserves the suffix side $uz$,
its arc, and its charge, so the sweep continues from $uq$.

\begin{table}[!htbp]
\centering
\small
\caption{The one-sided sector and the suffix after an advance.
For an advance with $u=p$, interchange the two sides in the
first two rows.}
\label{tab:advance-tasks}
\begin{tabularx}{\linewidth}{@{}llXl@{}}
\toprule
\textbf{Triangle} & \textbf{Retained sides} &
\textbf{Paths and receivers} & \textbf{Omitted label(s)}\\
\midrule
$pqu$ if $v=q$ & $pq,qu$ &
$p\ldots u$ on the old $P$ receiver. This sector is one-sided. & $z$\\
$uqz$ if $v=q$ & $uq$ &
The tails $u\ldots z$ and $q\ldots z$ on their old receivers. & $p$\\
$uvz$ if both advance & $uv$ &
The tails $u\ldots z$ and $v\ldots z$ on their old receivers. & $p,q$\\
\bottomrule
\end{tabularx}
\end{table}

When both endpoints advance, $u,v$ are fresh internal trace
labels on $P,Q$. In particular both sides have receivers. A
fresh label $A$ in the crossing cell will let us use the two
end receivers in Figure~\ref{fig:double-guide}. The following
lemma gives the geometric placement once $A$ has been chosen
in the target.

\begin{samepage}
\begin{lemma}[Double-advance placement]\label{lem:double-advance}
Let $pqz$ be an empty positive paid triangle with retained
base $pq$ and receiving polygons across $pz,qz$, with their
arcs reserved as in the task definition. Assume \eqref{eq:task}
and the relative exclusions \textup{(R)},
\textup{(G)} and \textup{(L)} for the old labels. There are
rational placements of fresh labels $u,v,A$ that preserve
the exclusions and fix the old positions. The points $u,v$
lie on the reserved arcs across $pz,qz$, respectively, and
$A$ pays $p,q,u,v$. We may choose $A$ on the open segment $qu$
if $B_p-a\le B_q-b$, and on the open segment $pv$ otherwise.

The receivers gain the ears $puz$ and $qvz$. The rest of
$pqz$ is partitioned into five positive paid triangles.
\[
\begin{array}{ll}
 uvz & \text{remaining tails, with retained base $uv$},\\
 pqA,\ uvA & \text{entry and exit receivers},\\
 puA,\ qvA & \text{active triangles along the two contours}.
\end{array}
\]
The remaining tails satisfy \eqref{eq:task} with the old
receivers across $uz,vz$. The active triangles $puA,qvA$
satisfy the reserve conditions with the old receivers across
$pu,qv$, the entry receiver across $pA,qA$, and the exit
receiver across $uA,vA$.
\end{lemma}
\end{samepage}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.83cm,y=.80cm,line cap=round,line join=round]
\begin{scope}
\coordinate (p) at (0,0);
\coordinate (q) at (4,0);
\coordinate (u) at (.56,1.48);
\coordinate (v) at (3.44,1.48);
\coordinate (z) at (2,3.5);
\coordinate (A) at (2,.64);
\coordinate (x) at (.11,.55);
\coordinate (s) at (3.97,.26);
\coordinate (y) at (3.82,.77);
\fill[rust!11] (p)--(x)--(u)--(v)--(y)--(s)--(q)--cycle;
\draw[ink,thick] (p)--(q) (u)--(v);
\draw[MidnightBlue,thick] (p)--(x)--(u)--(z);
\draw[sea,thick] (q)--(s)--(y)--(v)--(z);
\draw[ink,thin,dashed] (x)--(A)--(y) (u)--(A)--(v);
\vertex{x}{left}\vertex{y}{right}\vertex{s}{right}
\vertex{p}{below left}\vertex{q}{below right}\vertex{u}{left}
\vertex{v}{right}\vertex{z}{above}\vertex{A}{above left}
\node[font=\small,ink] at (2,-.56) {Target cell};
\end{scope}
\begin{scope}[xshift=4.25cm]
\coordinate (p) at (0,0);
\coordinate (q) at (4,0);
\coordinate (u) at (1,.62);
\coordinate (z) at (2,3.5);
\path[active region] (q)--(u)--(z)--cycle;
\draw[ink,thick] (p)--(q)--(z)--(u)--cycle;
\draw[ink,thick,dashed] (q)--(u);
\node[font=\small,text=MidnightBlue] at (2.50,1.34) {$quz$};
\vertex{p}{below left}\vertex{q}{below right}\vertex{u}{left}\vertex{z}{above}
\node[font=\small,ink] at (2,-.56) {After placing $u$};
\end{scope}
\begin{scope}[xshift=8.50cm]
\coordinate (p) at (0,0);
\coordinate (q) at (4,0);
\coordinate (u) at (1,.62);
\coordinate (v) at (3.16,1.0);
\coordinate (z) at (2,3.5);
\coordinate (A) at (1.69,.4774);
\path[receiver region] (p)--(q)--(A)--cycle (u)--(v)--(A)--cycle;
\path[active region] (p)--(A)--(u)--cycle (q)--(v)--(A)--cycle;
\draw[ink,thick] (p)--(q)--(v)--(z)--(u)--cycle (u)--(v) (p)--(A)--(v);
\draw[ink,thick,dashed] (q)--(u);
\vertex{p}{below left}\vertex{q}{below right}\vertex{u}{above left}
\vertex{v}{above right}\vertex{z}{above}\vertex{A}{below}
\node[font=\small,ink] at (2,-.56) {After placing $v$ and $A$};
\end{scope}
\end{tikzpicture}
\caption{A double advance. The left panel shows the worked
cell with cross edges $pq,uv$ and dashed spokes at $A$.
In the middle panel the temporary diagonal $qu$ bounds $quz$,
where $v$ will be placed. The right panel shows the placement
of $A$ on $qu$. The stippled triangles $pqA,uvA$ are the end
receivers, the lightly shaded triangles $puA,qvA$ are active,
and $uvz$ holds the remaining tails.}
\label{fig:double-guide}
\end{figure}

\paragraph{The worked cell.}
In the left panel of Figure~\ref{fig:double-guide}, the contours
are $(p,x,u)$ and $(q,s,y,v)$, and the cross edges are $pq,uv$.
The thirteen target faces are
\[
\begin{gathered}
   pqg,\quad pxf,\quad pfg,\quad qgs,\quad xfA,\quad xAu,\quad fgk,\\
   fAk,\quad gsk,\quad sky,\quad Auv,\quad Aky,\quad Ayv .
\end{gathered}
\]
The contacts of $A$ are $x,u$ on $P$ and $y,v$ on $Q$.
The other strict vertices $f,g,k$ have $P$ contacts $\{p,x\}$,
$\{p\}$ and the empty set, respectively, so the whole $P$
contour is clean. The only other full joint is $g$, which meets
$Q$ at $q,s$. Thus $A$ is the only listed joint and the cell
needs no deferral. Section~\ref{sec:wings} follows this same cell
through its two end partitions.

\paragraph{Choosing the joint in the target.}
If a listed joint survived preparation, use it as $A$.
Otherwise choose the last full joint with a contact at $p$.
The support of $pq$ is such a joint: it is strict because a
third vertex on the contour would give another cross edge.
In the empty-list case every full joint has its $P$ contacts
among $p,u$. The choice of $A$ and contact order give that
earlier joints meet $P$ only at $p$ and later ones only at
$u$. If a listed joint survived, its internal $P$ contact
gives the same restrictions by contact order and uniqueness.
These restrictions will be used in the end partitions.

The placement uses $qu$ as a temporary diagonal, or $pv$ after
interchanging the sides. Either of these edges, if present in
the target disk, would be a cross edge between $pq$ and $uv$.

\begin{proof}[Proof of Lemma~\ref{lem:double-advance}]
First locate the two arcs where they enter $pqz$ from the
base. Use those entry points to find open sets for $u,v$,
then place $A$ on the temporary diagonal.

\emph{The entry points.}
For the geometric argument exchange the side names if necessary
so that $X=B_p-a\le Y=B_q-b$. The original names are used
again in the target. Normalize the base to $p=(0,0),q=(1,0)$
and put $z=(s,h)$ with $h>0$. The frame uses $(q-p)/|pq|$
and a perpendicular unit vector, and the rescaling factor is
$1/|pq|$. Thus the similarity and its inverse are rational.
They preserve the exclusions, since the angle and incidence
tests are invariant and the two quartic expressions in
\textup{(L)} scale by the same factor.
The powers of $(x,0)$ with respect to the $P$ and $Q$ circles
are $x(x-\ell)$ and $(x-1)(x-r)$, where
\[
                  \ell=s-h\cot a,\qquad r=s+h\cot b .
\]
For example, for the $P$ circle the chord direction is $(s,h)$
and the active half-plane is the one containing $q$.
The circle equation is
$x^2+y^2-sx-hy+(hx-sy)\cot a=0$,
by the chord formula in Section~\ref{sec:reserve}. Reflection
gives the equation for the $Q$ circle on the base. By
\eqref{eq:task},
\[
                \ell<1,\qquad 0<r,\qquad \ell<r .
\]
The first two inequalities express the exteriority of $q,p$
to the opposite disks. The last follows from
$r-\ell=h(\cot a+\cot b)>0$, since $a,b>0$ and $a+b<\pi$.
Hence the two arcs enter the triangle from
the base at strictly separated points
\[
        u_0=(\max(0,\ell),0),\qquad v_0=(\min(1,r),0),
\]
and the open base interval between them is exterior to both
disks. Both powers are positive on this open interval.

Here is the entry calculation for the $P$ arc. For a point $u$
on that arc inside the triangle write
\[
 \xi=\angle pzu,\qquad \delta=\angle pqu,\qquad
 D=\angle qpu=X+\xi,\qquad \phi=\angle puq .
\]
The base angles of $puz$ at $p,z$ sum to $a$. Thus the part
of the arc inside $pqz$ uses precisely the interval
$\max(0,a-B_p)<\xi<\min(a,\angle pzq)$, as in the proof of
Lemma~\ref{lem:reserve}. The lower limit is $\max(0,-X)$.
At the lower limit, if it is zero, $u$ tends to $p$. Otherwise
$D$ tends to zero and $u$ tends to the second base intersection
$(\ell,0)$. Indeed $\ell=h(\cot B_p-\cot a)$ is nonpositive
exactly when $X\ge0$, with equality at tangency. Thus the lower end
of the open arc interval is $u_0$. As $u$ tends to this end,
\[
    \delta\longrightarrow 0,\qquad
    \xi\longrightarrow\max(0,-X),\qquad
    D\longrightarrow\max(0,X).
\]
The same calculation from the other side gives entry $v_0$
for the $Q$ arc and the limit $\max(0,-Y)$ for $\angle qzv$ there.

For early $u$ we have $\xi+\delta<\pi$ and $\phi>\xi$,
since $D+\xi+\delta\to |X|<\pi$ and $\phi=\pi-D-\delta$.
The points $q,z$ are on opposite sides of $up$. By the
tangent--chord theorem, the tangent ray at $u$ on the $q$
side of $up$ makes angle $\xi$ with $up$. The disk lies in
the half-plane of the tangent containing $p$. Since
$\phi>\xi$, the ray toward $q$ lies strictly in the other
half-plane after leaving $u$. Also $u$ is strictly exterior
to the $Q$ disk for early $u$, since $u_0$ is exterior to it.

\emph{The two circular placements.}
For $v$ inside $quz$ on the $Q$ arc write
\[
    \eta=\angle qzv,\qquad m=\angle uqv=Y-\delta+\eta,
    \qquad U=\angle quv .
\]
The required margins are
\begin{equation}\label{eq:double}
                m+U>D,\qquad \eta+D+U<\pi .
\end{equation}
To obtain them, first use $u_0$ as a reference apex. The ray
$q u_0$ has the same direction as $qp$, and $u_0$ is exterior
to the $Q$ disk. The arc interval calculation in $u_0qz$
therefore applies with the same angle $B_q$ and the same
entry $v_0$. In particular the arc has a nonempty open portion.
Choose a real reference $v$ on this portion close to $v_0$.
It is exterior to the $P$ disk by strict separation of the
base entries. At $u=u_0$ one has $m=Y+\eta\ge\max(0,Y)$, $U>0$
and the limiting $D$ is $\max(0,X)$. The first inequality in
\eqref{eq:double} follows from $X\le Y$. As the reference
$v$ tends to $v_0$, $U\to0$ and $\eta\to\max(0,-Y)$. The
second inequality therefore holds for an early reference
$v$, since $\max(0,-Y)+\max(0,X)<\pi$. The two positive
parts cannot both be nonzero when $X\le Y$, and each is
strictly less than $\pi$.

Fix this reference $v$. By continuity both inequalities,
the strict interior condition in $quz$, and the exteriority
conditions hold for all sufficiently early $u$ and then for
$v$ in an open arc around its reference position. Choose
the actual $u$ by the circular placement of
Lemma~\ref{lem:placements} on $pz$, paying $q$ and the
receiver. The two endpoints pay $q$, which is exterior by
\eqref{eq:task}. Now choose the actual $v$ by the same lemma
on $qz$, paying $u$ and its receiver. The first placement
pays $u$ to $q,z$ and the early choice puts it outside the
$Q$ disk. In this double advance the explicit angle tests
supply the margins; the circular placements need only the
exteriority and payment hypotheses of Lemma~\ref{lem:placements}.

The first split gives the ear $puz$ and triangles $pqu,quz$.
The second takes place inside $quz$ and gives the ear $qvz$
and triangles $quv,uvz$. In the suffix $uvz$ the charges
are $a-\xi,b-\eta$, whose sum is below $\pi$. The individual
slacks on $uz,vz$ follow from the exteriority of $v$ to the
$P$ disk and of $u$ to the $Q$ disk, respectively. Hence the
suffix with its retained base $uv$ satisfies \eqref{eq:task}.

\emph{Placement on the temporary diagonal.}
The points $p,v$ lie strictly on opposite sides of the line
through the paid segment $qu$, since $v$ is inside $quz$.
Let the trial position of $A$ vary on the open segment $qu$
near $u$. The tangent test puts it
outside the $P$ disk, and proximity to $u$ puts it outside
the $Q$ disk. The four triangles incident with the trial point
partition $pqu$ and $quv$. Test $puA$ and $qvA$ as active
triangles with $pqA$ and $uvA$ as their new receivers.
For counterclockwise $pqz$ in the geometric names, the positive
orders of the four triangles are $pqA,qvA,vuA,upA$, as is
seen by splitting $pqu$ and $quv$ at the point on $qu$.
The orders reverse with the orientation. Put
$\alpha=\angle qpA$ and $\mu=\angle uvA$. As $A$ tends to
$u$, $\alpha\to D$ and $\mu\to0$. The outside charges
on the two active triangles are as follows.
\begin{center}\begin{tabular}{@{}lll@{}}
\toprule
Triangle & Sides in order & Charges\\ \midrule
$puA$ & $pu,pA,uA$ & $\xi,\delta,\mu$\\
$qvA$ & $qv,qA,vA$ & $\eta,\alpha,U$\\ \bottomrule
\end{tabular}\end{center}
At $pu$ and $qv$ the slacks are positive by the exteriority of $A$
to the old disks. On $pA$ the opposite angles sum to
$\phi+\delta=\pi-D<\pi$, since $A$ lies on $uq$ and
$D>0$. On $uA$ the sum $\angle upA+\mu$ tends to zero.
On $qA$ it is $\angle qvA+\alpha$ and tends to
$\pi-m-U+D<\pi$. On $vA$ it is $m+U<\pi$ by the angle
sum in $quv$. Finally the total outside charges
$\xi+\delta+\mu$ and $\eta+\alpha+U$ are below $\pi$ for
$A$ close to $u$, by the early choice of $u$ and
\eqref{eq:double}. This gives independent reserves on both
active triangles. On the nonempty open subinterval given by
these strict tests, use Lemma~\ref{lem:placements} to choose
$A$, paying $q,u$ and the two off-line sites $p,v$. This
makes all five triangles paid and preserves the exclusions.
Undoing any interchange of the names gives the stated cells.
\end{proof}

\subsection{The two end partitions}\label{sec:wings}

Use the active triangles and receivers from
Lemma~\ref{lem:double-advance}, with the original path names.
The entry partition uses the portions of the contours before
the first contacts of $A$. The exit partition uses the portions
after its last contacts. The sectors between contacts on either
contour are one-sided.

\paragraph{Spokes and end disks.}
Expose all internal contacts of $A$ on the two contours in
order by reserve splits from $A$. Each exposed spoke is
retained. A sector between consecutive contacts on the same
contour is one-sided. For the entry end, let $x,y$ be the
first contacts on $P,Q$, respectively. The paths for the
partition are $A,x,\ldots,p$ and $A,y,\ldots,q$, joined by
$pq$. There are no further edges joining their exclusive
parts by the cross-edge condition. A strict vertex seeing
internal vertices of both paths would be a full joint of
the cell lying on the entry side of the separator $x,A,y$.
It is earlier than $A$ and hence has no $P$ contact other
than $p$, which is a prescribed endpoint. This verifies the
disjoint protection condition of Lemma~\ref{lem:partition}.
For the exit use the last contacts and reverse the two orders.

When both prescribed paths at an end have an internal vertex,
apply Lemma~\ref{lem:partition}. When one contact already is
the corresponding corner, use the length-one case of
Section~\ref{sec:partition}: remove that corner's fan, leaving
one wing with a clean free link. When both contacts are
corners, the end disk is the single end face.

\paragraph{The spokes in the worked cell.}
For Figure~\ref{fig:double-guide}, apply
Lemma~\ref{lem:double-advance} to place $u,v,A$. The first
contacts are $x,y$ and the last contacts are $u,v$. Expose
$x,y$ by splitting from $A$. The sectors between successive
contacts are the single faces $xAu,Ayv$, and $uvA$ is already
the exit face. The two wings to be drawn are therefore on
the entry side.

\paragraph{The smaller wing tasks.}
Use $x',y'$ for the last contacts on $P,Q$. Table~\ref{tab:crossing-children}
lists the resulting triangles and their receivers. A wing is
present only when its contact differs from the corresponding
corner. If one wing is absent, the surviving wing uses the
clean link from the length-one construction as its free path.
If both are absent, the end receiver is already the prescribed
face.

\begin{table}[!htbp]
\centering
\small
\caption{Tasks in the passed cell of a double advance. In a two-sided
wing the controlled path is the old interval on a $P$ receiver or the
free path in a $Q$ wing. In the last row $r,s$ are consecutive contacts
of $A$ along one contour.}
\label{tab:crossing-children}
\begin{tabularx}{\linewidth}{@{}llXl@{}}
\toprule
\textbf{Triangle} & \textbf{Retained sides} &
\textbf{Paths and receivers} & \textbf{Omitted label}\\
\midrule
$xAp$ & $xA$ & $x\ldots p$ on the old $P$ receiver. Free path $A\ldots p$ on $pqA$. & $z$\\
$yAq$ & $yA$ & $y\ldots q$ on the old $Q$ receiver. Free path $A\ldots q$ on $pqA$. & $z$\\
$x'Au$ & $x'A$ & $x'\ldots u$ on the old $P$ receiver. Free path $A\ldots u$ on $uvA$. & $z$\\
$y'Av$ & $y'A$ & $y'\ldots v$ on the old $Q$ receiver. Free path $A\ldots v$ on $uvA$. & $z$\\
$Ars$ & $Ar,As$ & $r\ldots s$ on its old contour receiver. This sector is one-sided. & $z$\\
\bottomrule
\end{tabularx}
\end{table}

For a two-sided partition take the $Q$ wing as the recipient
$E$. An internal vertex of its free path that was initially
protected has a contact on the old contour between the
endpoints of the prescribed $E$ path. This contact is before
the new task's tip and gives an actual cross edge. Hence
Lemma~\ref{lem:support} supplies the clean blocks between
crossings and up to the tip. In the fan case the free link
is clean by Lemma~\ref{lem:clean}. On the $P$ wing the old
contour inherits the clean blocks on the original portion,
by restriction to a subdisk. A possible extra edge from
a detour is the last edge toward the new tip, $p$ at the entry
or $u$ at the exit. If there was a detour, the chosen joint
still has an old internal $P$ contact, so neither wing
reaches an extra edge at the opposite end. An added last edge
can occur only in the child's terminal disk, since its endpoint is
the tip and is excluded from crossings. The terminal test omits
that edge and tests the remaining original subpath.
\paragraph{Handoff after a double advance.}
Each wing has only its three corners from
Table~\ref{tab:crossing-children} placed. Two wings at one end
share only $A$, and a between-contact sector has only its two
contacts and $A$ placed. The spoke splits preserve the reserves,
with zero charge on each retained spoke. The wings use the clean
blocks just proved, and the between-contact sectors are one-sided.

The spokes delimit disjoint subarcs on the old receivers. The
entry free paths use $Ap,Aq$ of $pqA$, and the exit free paths
use $Au,Av$ of $uvA$. By Lemma~\ref{lem:shared-receiver}, each
return leaves the other reservations available. After the free
paths at an end have returned, draw the prescribed middle
triangulation or fan in that end receiver. The old
receiver sides $uz,vz$ keep their arcs and charges. Among suffix
labels only $u,v,z$ are placed, so the sweep continues from $uv$
with \eqref{eq:task} and its prepared pieces.

\paragraph{Completing the worked cell.}
The prescribed entry paths are $(A,x,p)$ and $(A,y,s,q)$.
The vertex $f$ is protected by its contact $x$, while $g,k$
are protected on the $Q$ side by their contacts there.
There is no unprotected vertex to transfer, so the protected
sets are the final assignments. Their free paths are $(A,f,p)$
and $(A,k,g,q)$.
In the triangle $xAp$, retain $xA,xp$ and develop
$(A,f,p)$ on $pqA$. In $yAq$, retain $yA$ and develop
$(y,s,q)$ on the old $Q$ receiver and $(A,k,g,q)$ on $pqA$.
In the middle polygon the successive supports of $(A,k,g,q)$
are $f,f,p$, so the support changes at $g$. Within the second
wing, $yk,sk,sg$ are cross edges between its developing paths.

The enlarged receiver $pqA$ has rim $A,f,p,q,g,k$.
Draw its four faces $pqg,pfg,fgk,fAk$ by paid chords.
The $P$ wing contributes $pxf,xfA$, and the $Q$ wing
contributes $qgs,gsk,sky,Aky$. These six faces, the four middle
faces, and $xAu,Ayv,Auv$ give all thirteen faces. Continue at
the retained cross edge $uv$, with $uvz$ as the suffix face
in this example.\footnote{For an explicit completion, write the rim
as $(b_0,\ldots,b_6)=(p,x,u,v,y,s,q)$ and introduce a second
cycle $(c_0,\ldots,c_6)$ with $c_2=z$. Add the triangles
$b_i b_{i+1}c_i$, $b_{i+1}c_i c_{i+1}$, and $c_i c_{i+1}t$
for a new vertex $t$, with subscripts modulo seven. The original
face list has an induced rim and contains all its three-cycles.
The common neighbors of every nonadjacent pair form a clique, so
the disk has no induced four-cycle. Any new triangle is one of the
listed faces. A four-cycle through $t$ has a chord from $t$
if the vertex opposite it is on the $c$-cycle. Otherwise that
opposite vertex is $b_i$, and its two neighbors on the $c$-cycle
are adjacent. Consider a four-cycle using both old and new vertices
and avoiding $t$. If just one vertex is on either side, its two
neighbors across the collar are consecutive on their cycle, giving
a chord. If there are two vertices on each side, they cannot
alternate, since distinct $b$-vertices share at most one $c$-neighbor.
In the nonalternating order the adjacent old vertices must have
the form $b_i,b_{i+1}$. Avoiding chords would force the two remaining
vertices to be $c_{i-1},c_{i+1}$, which are nonadjacent. The new
$c$-cycle alone has no four-cycle. Lemma~\ref{lem:five-connectivity}
now gives $5$-connectivity.}

\Needspace{10\baselineskip}
\section{Terminal regions and completion of the induction}\label{sec:terminal-completion}

A terminal disk has no cross edge after its base. If neither
side develops, the disk is a single face. If one side develops,
use Section~\ref{sec:one-side}. When both develop, place a joint
$A$ and expose its spokes to the two contours up to its last
contacts $p,q$ before $z$. After removing the entry wings and
the sectors between successive spokes, the two active triangles
are $pAz$ and $qAz$. The entry corners are denoted by $p_0,q_0$
to distinguish them from the last contacts $p,q$. The remaining
disk has three cases.
\begin{itemize}
\item If there is no retained following joint and $Az$ is a
target edge, retain it and fill the two one-sided sectors.
\item If there is no retained following joint and $Az$ is
absent, the support $L$ of $pA$ supplies a common receiver
$LAz$ for two smaller tasks.
\item If the preparation retained a following joint $B$, set
aside the sector at the tip. A smaller task places its corner
$T$ on the new receiver, after which that sector can be filled.
\end{itemize}

\subsection{The ordinary terminal construction}\label{sec:terminal}

\paragraph{The joint and the entry receiver.}
The ordinary and special constructions use the same placement
at the entry corners $p_0,q_0$. Use the selected joint $A$ if
the preparation chose one. Any full joint after a listed joint
also has a contact strictly after $p_0$ on $P$, by the order of
contacts. That contact precedes $z$ by the definition of a full
joint. Thus $A$ is the last full joint in the ordinary case and
$B$ is the next full joint after $A$ in the special case.
If the list is empty, choose the last full joint as $A$. The
third vertex of the face at $p_0q_0$ supplies a full joint in that
case. It is strict because a third vertex on either contour
before $z$ would give a further cross edge, and $z$ would give
a chord of each developing contour. In every case, earlier
full joints have only the $P$ contact $p_0$.

Choose a point in the open base interval exterior to both old
circumdisks, which exists by Section~\ref{sec:crossing}. Consider
a trial point $A$ inside $p_0q_0z$ near that point. The triangle
$p_0q_0A$ is the entry receiver, leaving $p_0Az,q_0Az$ active.
Put $\delta=\angle p_0q_0A$, $\alpha=\angle q_0p_0A$,
and $C=\angle p_0zq_0$. The opposite angle sums at $p_0A$ and
$q_0A$ are bounded by $\delta+C$ and $\alpha+C$, both below
$\pi$ since $\delta<B_{q_0}$ and $\alpha<B_{p_0}$. At $Az$
the sum is $B_{p_0}+B_{q_0}-\alpha-\delta<\pi$. At $p_0z$
and $q_0z$ the slacks are positive by strict exteriority of $A$.

The outside contribution sums of the individual triangles,
including the neighboring angle across $Az$, are
$a+\delta+\angle Aq_0z=a+B_{q_0}$ and
$b+\alpha+\angle Ap_0z=b+B_{p_0}$. Here $a,b$ are the old
receiver charges. Both sums are below $\pi$ by \eqref{eq:task}.
The outside charge on the perimeter of the pair is
$a+b+\delta+\alpha$. Since $a+b<\pi$ and
$\alpha,\delta\to0$ as $A$ approaches the chosen base point,
this sum is also below $\pi$ on an open slot. By
Lemma~\ref{lem:reserve-tests}, all reserve tests hold in that
slot. Use Lemma~\ref{lem:placements} to place $A$ there paying
$p_0,q_0,z$.

Expose the contacts of $A$ on both contours before $z$ by
Lemma~\ref{lem:reserve}, retaining each spoke. The reserve
update preserves the shares on the common side $Az$. Use
the entry partition of Section~\ref{sec:wings}. The absence of
further cross edges and the restriction on earlier full joints
give its two separation hypotheses. The sectors between
successive spokes on a contour are one-sided. Write $p,q$ for
the last contacts of $A$ before $z$. The residual disk is bounded by
$A,p,\ldots,z,\ldots,q,A$ and has retained edges $Ap,Aq$.
If preparation added a first edge to $P$, $A$ retains an old
internal $P$ contact. The added edge is the final edge toward
the tip of the entry wing, so it is exempt there and absent from
the residual $P$ tail. The final edge of that tail at $z$
is still exempt.

\paragraph{Handoff at the terminal entry and spokes.}
The wings and sectors have only their corners placed and meet
the reserve and control conditions as in Section~\ref{sec:wings}.
The entry free paths use $Ap_0,Aq_0$ of $p_0q_0A$. The old
contour intervals up to $p,q$ have interiors disjoint from the
two tail arcs. Lemma~\ref{lem:shared-receiver} keeps the tails
available while the entry and sectors are drawn. Complete the
entry polygon or fan after its free paths return. The retained
spokes $Ap,Aq$ bound the residual disk, in which only $p,A,q,z$
are placed. The residual pair keeps its reserves across $Az$,
and the $P$ tail keeps its control up to the exempt last edge.

\paragraph{Completing the tails when there is no following joint.}
If $Az$ is a target edge, retain the paid segment $Az$. The
cut along it gives two one-sided tasks, with $pA$ and $qA$
as their respective bases. Only their corners are placed, and
each uses its own old tail arc. Retaining $Az$ preserves the
reserves. The two drawings meet along this fixed edge.

Suppose $Az$ is absent. Let $L$ be the third vertex of the
face at $pA$ in the residual disk. It is strict there. Indeed,
it cannot be $z$ because $Az$ is absent, and an internal vertex
of either tail would be a contact of $A$ later than $p$ or $q$.
The remaining candidate is $q$, which would require $pq$.
That cross edge is absent, except that if $p=p_0$ and $q=q_0$,
the old base $p_0q_0$ belongs to the entry disk already cut off.

Use $a,b$ for the remaining outside charges on $pz,qz$,
with charge zero for a retained side. Write
\[
 c=\angle Apz,\qquad d=\angle pAz,\qquad
 e=\angle Aqz,\qquad f=\angle qAz .
\]
The active pair has shared slack at $Az$ and zero outside charges
on $Ap,Aq$. Its reserve tests give
\[
 a+b<\pi,\quad a+e<\pi,\quad b+c<\pi,\qquad
 a+d<\pi,\quad b+f<\pi,\quad c+e<\pi.
\]
The first three come from the total perimeter charge and the two
individual triangles. The last three are the slack tests on
$pz,qz,Az$. The angle sum in $pAz$ gives $c+d<\pi$.
It follows that both $a$ and $c$ are strictly below each of
$\pi-b,\pi-d,\pi-e$, so we can choose
\[
                 \max(a,c)<t<\pi-\max(b,d,e).
\]
Figure~\ref{fig:ordinary-terminal} distinguishes the reference
position from the actual placement.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[scale=.88,line cap=round,line join=round]
\begin{scope}
\coordinate (p) at (0,0);
\coordinate (A) at (3.6,0);
\coordinate (z) at (1.25,2.50);
\coordinate (q) at (4.35,2.70);
\coordinate (L0) at (1.58,0);
\fill[MidnightBlue!8] (p)--(A)--(q)--(z)--cycle;
\draw[ink,thick] (p)--(A)--(q)--(z)--cycle (A)--(z);
\draw[rust,dashed,thick] (L0)--(z);
\draw[rust,thin] (1.98,0) arc[start angle=0,end angle=97.52,radius=.40];
\node[rust,font=\small] at (1.88,.27) {$t$};
\vertex{p}{left}\vertex{A}{below right}\vertex{q}{right}\vertex{z}{above}
\fill[ink] (L0) circle (1.55pt) node[below,font=\small] {$L_0$};
\node[ink,font=\small] at (2.1,-.66) {Reference angle on $pA$};
\end{scope}
\begin{scope}[xshift=5.20cm]
\coordinate (p) at (0,0);
\coordinate (A) at (3.6,0);
\coordinate (z) at (1.25,2.50);
\coordinate (q) at (4.35,2.70);
\coordinate (L) at (1.63,.18);
\path[finished region] (p)--(A)--(L)--cycle;
\fill[MidnightBlue!8] (p)--(L)--(z)--cycle (q)--(z)--(A)--cycle;
\path[receiver region] (L)--(A)--(z)--cycle;
\draw[ink,thick] (p)--(A)--(q)--(z)--cycle (p)--(L)--(A);
\draw[sea,thick] (L)--(z)--(A);
\node[MidnightBlue,font=\small] at (.95,.71) {$pLz$};
\node[MidnightBlue,font=\small] at (3.25,1.61) {$qAz$};
\node[sea,font=\small,fill=sea!13,inner sep=1pt] at (2.03,1.03) {$LAz$};
\vertex{p}{left}\vertex{A}{below right}\vertex{q}{right}\vertex{z}{above}
\vertex{L}{below left}
\node[ink,font=\small] at (2.1,-.66) {Two tasks with receiver $LAz$};
\end{scope}
\end{tikzpicture}
\caption{The ordinary terminal cut when $Az$ is absent from the target.
Left: the reference point $L_0$ on $pA$ sets the angle
$t=\angle AL_0z$. Right: the actual point $L$ lies inside $pAz$.
Keep the hatched face $pAL$. The two active triangles $pLz,qAz$
use different sides of the stippled receiver $LAz$.}
\label{fig:ordinary-terminal}
\end{figure}

For a reference position $L_0=(1-r)p+rA$ with $0<r<1$,
\[
          \cot\angle AL_0z=(1-r)\cot c-r\cot d.
\]
Indeed, in coordinates with $p=(0,0)$, $A=(\ell,0)$ and
$z=(x,y)$ with $y>0$, the cotangent is $(x-r\ell)/y$.
Thus $\angle AL_0z$ increases continuously from $c$ to $\pi-d$.
The chosen $t$ lies strictly between these limits, so there
is a unique $L_0$ with that angle. At $L_0$ both $pL_0z$
and $L_0Az$ have positive area.

For a trial point $L$ inside $pAz$ near $L_0$, keep $pAL$
and use $LAz$ as a receiver. Retain the bases $pL$ and $qA$.
The limiting tests for the two active triangles are
\[
\begin{array}{c|ccc}
 & \text{old side} & \text{new receiver side}
 & \text{total outside charge} \\ \hline
 pLz & a+\pi-t<\pi & d+c<\pi & a+d<\pi \\
 qAz & b+f<\pi    & t+e<\pi & b+t<\pi
\end{array}
\]
In the first row, the opposite angles at $L_0$ and $p$ are
$\pi-t$ and $c$, and the receiver contributes angle $d$
on $L_0z$. In the second row, the receiver contributes
$t$ on $Az$, and the test at $qz$ is unchanged. The bound
on $t$ and the previous reserve inequalities give all six
strict tests. They persist on a nonempty open set of choices
inside $pAz$ near $L_0$. Choose $L$ there by
Lemma~\ref{lem:placements}, paying $p,A,z$.

In the target, remove the face $pAL$ and its boundary edge
$pA$. For Lemma~\ref{lem:partition} the two prescribed paths are
$(z,\ldots,p,L)$ and $(z,\ldots,q,A)$, read back along the old
tails from $z$. The joining edge is $LA$, and each path has at
least two edges. There is no other edge between their exclusive
parts. The old tails have no cross edge, $pA$ has been removed,
and $A$ has no contact on the $P$ tail beyond $p$.
Also $L$ has no contact on the $Q$ tail before $z$. Together
with its edge to $p$, such a contact would make $L$ a full
joint on the tip side of $p,A,q$, after the last full joint.
The internal vertices of the prescribed paths are exactly the
vertices of the old tails before $z$, including $p,q$. A strict vertex
seeing both sets would likewise be a later full joint. This
checks disjoint protection.

Transfer toward the $Q$ side. In the $P$ child control the
old tail. Its last edge remains exempt, and its other intervals
inherit the clean blocks by restriction. In the $Q$ child
control the free path. Each of its initially protected internal
vertices has a contact on the old $Q$ tail before $z$, since
$z,A$ are the prescribed endpoints. The edge belongs to the
induced child disk, so it is a cross edge. Lemma~\ref{lem:support}
gives the required clean blocks between crossings and at the tip.

\paragraph{Handoff after placing $L$.}
The two disks meet only at $z$, and only their respective
corners are placed. The first uses the old $P$ blocks and the
second uses the blocks from the transfer argument. The strict
reserve tests persist at $L$. Keep $pAL$ fixed. In addition to
their old tail arcs, the tasks use the arcs across $Lz,Az$ in
$LAz$, as listed in Table~\ref{tab:ordinary-children}. By
Lemma~\ref{lem:shared-receiver}, the first return leaves the
other reservation available. After both returns, the free paths
and the side $LA$ bound the middle polygon. Draw its prescribed
faces by paid chords.

\begin{table}[!htbp]
\centering
\small
\caption{Tasks on the two tails in the ordinary terminal cut.
Here $p,q$ are the last contacts of $A$ before $z$.
In the two-sided rows, control is imposed on the old $P$ tail
in $pLz$ and the free path in $qAz$.}
\label{tab:ordinary-children}
\begin{tabularx}{\linewidth}{@{}lllXl@{}}
\toprule
\textbf{Case} & \textbf{Triangle} & \textbf{Retained sides}
& \textbf{Paths and receivers} & \textbf{Omitted label}\\
\midrule
$Az$ present & $pAz$ & $pA,Az$ & $p\ldots z$ on the old $P$ receiver. & $q$\\
$Az$ present & $qAz$ & $qA,Az$ & $q\ldots z$ on the old $Q$ receiver. & $p$\\
$Az$ absent & $pLz$ & $pL$ & $p\ldots z$ on the old $P$ receiver.
Free path $L\ldots z$ on $LAz$. & $q$\\
$Az$ absent & $qAz$ & $qA$ & $q\ldots z$ on the old $Q$ receiver.
Free path $A\ldots z$ on $LAz$. & $p$\\
\bottomrule
\end{tabularx}
\end{table}
\FloatBarrier

\subsection{The special terminal cut}\label{sec:blocker}

Let $B$ be the retained following joint, $u$ its first $P$
contact, and $v$ any of its $Q$ contacts before $z$. By contact
order $u$ is at or after $p$, and $v$ is at or after $q$.
In the direct case $T=B$ sees $z$. Otherwise $B$ has the single
$P$ contact $u$ and $T$ is the first neighbor of $z$ in the link
interval from $B$ toward the successor of $u$ specified in
Section~\ref{sec:successor}. The separator $(u,B,v)$ comes
after $(p,A,q)$, so $B$ lies strictly in the residual disk.
When $T\ne B$, the link order at $u$ puts $uT$ on the tip side
of $(u,B,v)$. Thus $T$ is strict in the residual disk as well.
Figure~\ref{fig:terminal} shows the walk obstruction, the cut
in the target, and the geometric cut after $T$ returns.

The separator $(u,B,v)$ puts the earlier $P$ vertices on the
side toward $A$ and the $P$ vertices after $u$ on the side
toward $z$. The arc $(u,T,z)$ cuts off the disk along the old
$P$ tail from $u$ to $z$. It meets the remaining disk exactly
along that arc. If $T\ne B$, the spoke $uB$ precedes $uT$ in
the link at $u$, so $uB$ and $B$ lie in the remaining disk.
There the prescribed paths are
\[
             D=(A,p,\ldots,u),\qquad E=(A,q,\ldots,z,T)
\]
with joining edge $uT$. When $p=u$, the first path is $(A,u)$.
Chords within $E$ are permitted.

\paragraph{Partition and fan cases.}
The only edge between the exclusive parts of $D,E$ is $uT$.
An edge between the old contours before $z$ would be a cross
edge. By inducedness of $P$, the only possible edge from the
$P$ part of $D$ to $z$ is $uz$ when the tail is a single edge.
That edge lies in the detached disk. An edge from $T$ to a
$D$ vertex before $u$ would cross $(u,B,v)$ when $T\ne B$,
or contradict the first-contact choice of $u$ when $T=B$.

A strict vertex that sees an internal vertex of $D$ sees
an old $P$ vertex from $p$ up to but excluding $u$. If it
also sees $Q$ before $z$, it is a full joint after $A$ and
before $B$, by its location in the residual disk and the order
of $P$ contacts. The choice of $B$ rules this out. If it
sees $z$, its two-edge path from the earlier $P$ vertex to
$z$ must cross $(u,B,v)$. The only possible shared interior
vertex of the two paths is $B$, which has no $P$ contact
before $u$. Thus this strict vertex has no internal contact
on $E$. When $p\ne u$ this proves disjoint protection for
Lemma~\ref{lem:partition}, with transfers toward $E$. When
$p=u$ the length-one construction of Section~\ref{sec:partition}
removes the $u$-fan between $A$ and $T$.

\paragraph{The path into the new receiver.}
Write $U=A\ldots T$ for the free path on the $E$ side. We
first show that it contains $B$ and that its interval from
$B$ to $T$ follows the link of $u$. If $B=T$, this interval
is a single vertex. In the fan case $U$ is the link of $u$
from $A$ to $T$, and $B$ belongs to it by the edge $uB$.

In the partition case with $B\ne T$, its contact at $v$
protects $B$ on $E$, since $v$ is internal to $E$ even when
$v=q$. The edge $uB$ prevents $B$ from being strict in the
$E$ subdisk. Since $B$ lies off the prescribed path $E$,
it lies on $U$. The edge $uB$ belongs to the middle polygon
because its endpoints belong to different assigned sides.
It cuts off the subpolygon bounded by $uB$, the $B$-to-$T$
interval of $U$, and $Tu$. This subpolygon has no interior
vertices. Every diagonal in it must be incident with $u$,
since any other would be a chord of $U$. Hence its faces are
the consecutive faces at $u$ from $B$ to $T$. In the disk on
the $A$ side of the cut, that is the part of the link from
$B$ toward the new last neighbor $T$.

The part of $U$ before $B$ lies on the entry side of $(u,B,v)$.
It starts at $A$, avoids $u,v$, and meets the separator only
at $B$. Therefore no vertex of $U$ before $B$ sees $z$ in
the residual disk. On the link interval from $B$ to $T$,
only $T$ sees $z$ by its first-neighbor choice, including the
single-vertex case. Thus appending $Tz$ gives an induced
path to the tip. The child on the $E$ side has base $qA$
and paths $(U,z)$ and $q\ldots z$.

The edge $Bv$ belongs to this child. It remains by inducedness
in the partition case. In the fan case a removed face at $u$
containing $Bv$ would require the forbidden cross edge $uv$.
Hence $Bv$ is a cross edge of the child, even when $v=q$.
Before $B$, every initially protected internal vertex of $U$
has a contact on $Q$ before $z$, since the separation rules
out a contact at $z$. Thus each interval on $(U,z)$ up to the
crossing $Bv$ has only transferred internal vertices and
Lemma~\ref{lem:support} supplies its blocks in the partition
case. Any interval after that crossing lies on the supported
link from $B$ to $T$, apart from the exempt final edge $Tz$.
It is clean by Lemma~\ref{lem:clean}, with $u$ outside the
child. In the fan case the whole link $U$ is clean.
When the $D$ child is present, control the old path $p\ldots u$.
It lies in the controlled portion of the old $P$ tail before
$z$ and inherits its blocks.

\paragraph{Availability of the detached sector.}
If $p\ne u$, split $pz$ from $A$ at $u$ by
Lemma~\ref{lem:reserve}. Keep $pAu$ active and use $Auz$
as a receiver. If $p=u$, use the existing triangle $pAz$
as that receiver and omit the $D$ task. In both cases the
receiver supplies the same opposite angles as when it was
active, so this change preserves the reserves of the remaining
triangles.

The first two tasks in Table~\ref{tab:special-children} reserve
only the sides $Au,Az$ of $Auz$. The trace $(U,z)$ on $Az$
has $T$ as an internal vertex. The side $uz$ is shared by
$Auz$ and the old $P$ receiver. When the split at $u$ is
needed, it keeps the old $P$ circle, so $A$ is still strictly
outside its disk. Lemma~\ref{lem:shared-receiver} keeps $uz$
as a side of both cells and preserves its charge on the old
$P$ receiver while the first tasks run.

\begin{samepage}
\begin{lemma}[The detached sector is available for every return]\label{lem:terminal-return}
Let $Auz$ be a paid receiving triangle. Suppose the old receiver
across $uz$ keeps that side and $A$ is strictly outside its
circumdisk. Develop the paths assigned to $Au$ and $Az$ on the
reserved arcs of $Auz$, keeping the enlarged receiver as a single
cyclic cell and keeping $uz$ as a side. Allow the first path to
be the single edge $Au$. Suppose the path from $A$ to $z$ has
an internal vertex, and let $T$ be its last vertex before $z$.

For every return of the prescribed traces, the chord $uT$ cuts
off an empty paid triangle $uTz$ from the enlarged receiver.
With $uT,Tz$ retained, the triangle has the reserves for a
one-sided task on $uz$ into the old receiver.
\end{lemma}
\end{samepage}

\begin{proof}
\emph{Exteriority.}
The two receiver circles are distinct because $A$ is exterior
to the old disk. They share $u,z$, so their only intersections
are those two points. The arc of the new circle from $u$ to
$z$ through $A$, excluding its endpoints, therefore lies
strictly outside the old disk. The entire reserved open arc
on $Az$ lies in this arc, so every possible $T$ is exterior.
The chord test in Section~\ref{sec:reserve} gives positive
slack across $uz$. The other two sides are retained and thus
have positive slack, and the only outside contribution is
the old receiver's charge on $uz$, which is less than $\pi$.
The single-triangle reserve test applies.

\emph{Recovering the empty triangle.}
The returned trace includes $Tz$ as a side. In particular,
any ears temporarily deferred along $Tz$ have been restored
on the side of that chord opposite $u$. The receiver has
cyclic order $u,\ldots,A,\ldots,T,z$ and keeps $zu$ as a side.
Thus $z$ has neighbors $T,u$ on its boundary. The paid chord
$uT$ cuts off the empty ear $uTz$, leaving the middle polygon
on the side toward $A$ (Figure~\ref{fig:terminal}).
\end{proof}

\paragraph{Handoff at the special terminal cut.}
\emph{Placed labels.} The first tasks have only their corners
placed, $p,A,u$ on the $D$ side when present and $q,A,z$ on
the $E$ side. The detached sector starts later, with just
$u,T,z$ placed.
\emph{Receiver arcs.} The first tasks use the arcs just assigned.
The old $uz$ arc stays available for the detached sector.
\emph{Reserves and control.} The split and retirement preserve
the first reserves. The $D$ child inherits the old blocks, and
the $E$ child uses the crossing $Bv$ and the clean link beyond
it. Lemma~\ref{lem:terminal-return} gives the reserves for the
last task, which is one-sided.
\emph{Joining.} Keep the enlarged $Auz$ as a single cell until
its prescribed paths return, including the restored side $Tz$.
In the final dissection of $Auz$, cut off $uTz$ and draw the
middle polygon on the $A$ side of $uT$. When $p=u$, the
retained edge $Au$ bounds this polygon, whose faces are the
removed $u$-fan. Fill the detached sector across $uz$. If its
tail is just the edge $uz$, the detached triangle already
draws its single face.

\begin{table}[!htbp]
\centering
\small
\caption{Tasks in the special terminal cut. The $D$ and $E$
tasks use different sides of $Auz$. Their controlled paths are
the old $P$ interval in $pAu$ and $(U,z)$ in $qAz$.
The detached sector is filled after $T$ has a position.}
\label{tab:special-children}
\begin{tabularx}{\linewidth}{@{}llXl@{}}
\toprule
\textbf{Triangle} & \textbf{Retained sides} &
\textbf{Paths and receivers} & \textbf{Omitted label}\\
\midrule
$pAu$ if $p\ne u$ & $pA$ &
$p\ldots u$ on the old $P$ receiver. Free path $A\ldots u$ on $Auz$. & $z$\\
$qAz$ & $qA$ &
$q\ldots z$ on the old $Q$ receiver. The path $(U,z)$ on $Auz$. & $u$\\
$uTz$ after $T$ returns & $uT,Tz$ &
$u\ldots z$ on the old $P$ receiver. & $A$\\
\bottomrule
\end{tabularx}
\end{table}

\begin{figure}[!htb]\centering
\begin{minipage}[t]{.32\textwidth}
\centering
\textbf{1. Tip contact}\par\smallskip
\begin{tikzpicture}[scale=.70,line cap=round,line join=round]
\path[use as bounding box] (-3.10,-2.65) rectangle (3.10,2.80);
\begin{scope}[shift={(1.30,.68)}]
\coordinate (u) at (-2.65,-.69);
\coordinate (s) at (-1.55,-1.88);
\coordinate (z) at (0,-2.25);
\coordinate (T) at (-.49,-1.08);
\coordinate (B) at (0,.19);
\path[active region] (u)--(s)--(T)--(B)--cycle;
\draw[sea,very thick] (-2.79,.58)--(u)--(s)--(z);
\draw[ink,thin] (u)--(T) (u)--(B);
\draw[MidnightBlue,thick] (s)--(T)--(B);
\path (s)--(T) coordinate[pos=.25] (aa) coordinate[pos=.70] (bb);
\path (T)--(B) coordinate[pos=.25] (cc) coordinate[pos=.70] (dd);
\draw[MidnightBlue,thick,->,>=stealth] (aa)--(bb);
\draw[MidnightBlue,thick,->,>=stealth] (cc)--(dd);
\draw[rust,very thick] (T)--(z);
\vertex{u}{left}\vertex{s}{below left}\vertex{z}{below right}
\vertex{T}{right}\vertex{B}{above}
\end{scope}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.32\textwidth}
\centering
\textbf{2. Set aside the sector}\par\smallskip
\begin{tikzpicture}[scale=.70,line cap=round,line join=round]
\path[use as bounding box] (-3.10,-2.65) rectangle (3.10,2.80);
\coordinate(A) at (0,2.3);\coordinate(p) at (-2.4,1.38);\coordinate(q) at (2.4,1.38);
\coordinate(u) at (-2.65,-.69);\coordinate(v) at (2.45,-.32);\coordinate(z) at (0,-2.25);
\coordinate(s) at (-1.55,-1.88);
\coordinate(T) at (-.49,-1.08);\coordinate(B) at (0,.19);
\path[reserved region] (u)--(s)--(z)--(T)--cycle;
\draw[ink,thick](p)--(A)--(q);
\draw[sea,very thick](p)--(-2.82,.5)--(u)--(s)--(z);
\draw[blue!65!ink,very thick](q)--(v)--(1.42,-1.58)--(z);
\draw[rust,very thick](u)--(B)--(v) (u)--(T)--(z);
\draw[sea,thick,dashed](A)--(-1.23,1.03)--(u);
\draw[ink,thick,dashed](A)--(.66,1.3)--(B)--(T);
\foreach \i/\j in {A/above,p/left,q/right,v/right,z/below,s/below left,T/below left,u/left,B/right}{\vertex{\i}{\j}}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.32\textwidth}
\centering
\textbf{3. Cut off $uTz$}\par\smallskip
\begin{tikzpicture}[scale=1.06,line cap=round,line join=round]
\path[use as bounding box] (-2.45,-1.08) rectangle (2.45,2.52);
\coordinate (u) at (-2,0);\coordinate(z) at (2,0);\coordinate(A) at (0,1.6);
\coordinate (O) at (0,-.45);
\foreach \name/\ang in {B/66,T/46,L/134,R/79}{\path (O) ++(\ang:2.05) coordinate(\name);}
\path[reserved region] (u)--(T)--(z)--cycle;
\fill[blue!5](u)--(L)--(A)--(R)--(B)--(T)--cycle;
\draw[thin,ink!38,dashed](u)--(A)--(z);
\draw[ink,thick](u)--(L)--(A)--(R)--(B)--(T)--(z)--cycle;
\draw[thin,ink!50](u)--(B) (L)--(B) (L)--(R);
\draw[ink!65,thin](u) arc (167.31962:12.68038:2.05);
\draw[sea,very thick,dash pattern=on 3pt off 2pt](u) arc (104.47751:75.52249:8);
\draw[rust,very thick](u)--(T);
\foreach \i/\j in {A/above,u/below,z/below,B/above right,T/right}{\vertex{\i}{\j}}
\end{tikzpicture}
\end{minipage}
\caption{The special terminal cut when $B\ne T$. The first two
panels show the target. Walking along the link of $u$ from its
successor $s$ toward $B$ would expose $T$ and create the chord
$Tz$ of the contour. Set aside the hatched sector along the old
$P$ tail, bounded by $uT,Tz$ and that tail. The dashed paths
and $uT$ bound the middle polygon. In the drawing, once the
two paths into $Auz$ return, the paid chord $uT$ cuts off the
hatched triangle $uTz$ for that sector. The open solid arc from
$A$ to $z$ avoiding $u$ is exterior to the old circumdisk.
The old receiver's reserved arc across $uz$ is dashed.}
\label{fig:terminal}
\end{figure}

\subsection{Descent and compatibility}\label{sec:descent}

\paragraph{The two inductions.}
The main induction is on the number of vertices of a triangular
task. A task with triangular boundary consists of one face,
since the ambient sphere has a vertex outside the disk and
every three-cycle is facial. In the one-sided construction,
the spokes divide the task into sectors. A recursive call occurs
only after removing a fan from a sector, so the child omits the
apex.

With two developing sides, the preparation of
Lemma~\ref{lem:prepare-cells} uses induction on the number of
strict vertices of a piece. Deferring a face moves a strict
vertex onto the contour, and cutting at the new cross edges
does not create strict vertices. This induction determines the
cuts before placements. It produces a finite list of prepared
pieces without invoking the drawing theorem.

The geometric sweep processes this list in order. Its passed
sectors omit $z$, and each advance replaces at least one base
endpoint with a later contour vertex. Continuing along the
prepared suffix is part of the same sweep. In a terminal disk,
each entry wing omits $z$ and each sector between consecutive
contacts omits the opposite contour. The omitted labels for the
remaining tail tasks are in Tables~\ref{tab:ordinary-children}
and~\ref{tab:special-children}. In particular the detached
sector omits $A$. These omissions give strictly smaller target
order at every drawing call.

\paragraph{Placed labels and shared sides.}
Across a crossing or spoke cut, the only shared labels are its
two placed endpoints. The two disks of a partition meet only at
their common placed corner. Their traces supply all positions
for the middle polygon.
At the special cut the first tasks place $T$ and leave the interior
of the old $P$ tail from $u$ to $z$ unplaced, so the detached
sector starts with just $u,T,z$ placed. Each child uses the same
ambient sphere and exterior witness.

\paragraph{Restoring deferred faces and joining the drawings.}
As the subintervals on each input receiver finish, restore any
recorded deferral whose descendants have all been restored.
Figure~\ref{fig:link-walk} shows the resulting order for three
faces. Lemma~\ref{lem:shared-receiver} gives the exact required
traces and preserves all other sides. Each input receiver is
still a single paid cyclic cell containing its original polygon.

Once the assigned traces on a receiver created within the task
have returned, draw its prescribed fan or middle polygon by
paid chords. In the special cut, first separate $uTz$ by $uT$
and then fill the detached sector across $uz$, keeping $uT,Tz$
fixed. The pieces agree along retained sides. The receiver
operations change cells only within their union, so the new
faces have disjoint interiors and meet along the prescribed
boundaries. The relative placement rules preserve old positions
and the exclusions. This completes the proof of
Theorem~\ref{th:extension}.

\section{From triangulations to planar graphs}\label{sec:reduction}

We construct a paid drawing of a sphere triangulation inside
a prescribed paid triangle. A separating triangle gives two
smaller triangulations. In its absence, the first lemma produces
a quadrangular disk. A four-wheel is filled by a single
placement. In the other case, the next two lemmas prepare a paid
pentagonal rim and fill the disk by two applications of
Theorem~\ref{th:extension}. The prescribed-exterior lemma combines
these steps. We first recall the triangulation reduction of
Part~I~\cite[Lemma~1.7]{PartI}.
For a simple planar graph with at least three vertices, take an
edge-maximal simple planar supergraph on the same vertex set and
fix a sphere embedding. It is connected, since two components
incident with the same face could be joined through that face.
At a cut vertex $v$, take consecutive incident edges $vu,vw$
whose other endpoints lie in different components after deletion
of $v$. Then $uw$ is absent and could be added through the face
between those edges. Thus the supergraph is $2$-connected, and
each facial boundary is a cycle. If one of these cycles has at
least four vertices, choose four in cyclic order. The two edges
joining alternating pairs cannot both be drawn in the disk on
the other side of the cycle. At least one is absent and can be
added through the face. Hence the supergraph is a triangulation.

A cycle in a sphere triangulation is \emph{separating} if each
open side of the cycle contains a vertex. In a triangulated
disk, the boundary cycle is its \emph{rim}. A \emph{four-wheel}
is a disk with a four-cycle rim and a single strict vertex
adjacent to all four rim vertices. A disk is \emph{primitive}
if it has an induced four-cycle rim and at least one strict
vertex, all three-cycles in the disk bound faces of the disk,
the rim is its only induced four-cycle, and every strict vertex
has degree at least five. Inducedness and degrees here refer to
the graph of the disk.

\begin{lemma}[Quadrangular reduction]\label{lem:quadrangular-reduction}
Let a simple sphere triangulation with at least five vertices have
a designated exterior face and no separating triangle.
\begin{enumerate}
\item If there is a separating four-cycle, one can be chosen so that
the disk on its side away from the exterior face is a four-wheel
or a primitive disk. Replacing that disk by two triangles on either
diagonal of its rim gives a smaller simple triangulation with the
same exterior face.
\item If there is no separating four-cycle, take an exterior edge
$ij$ with incident faces $ijk$ (the exterior) and $ijl$. Then $kl$
is absent. Removing the two open faces and their common open
edge $ij$ leaves a primitive disk with rim $i,l,j,k$.
\end{enumerate}
\end{lemma}

\begin{proof}
Every three-cycle bounds a face, since an open side without
vertices is itself a face. An edge between nonconsecutive
neighbors would form a nonfacial
triangle with the vertex. Thus a vertex of degree four has an
induced four-cycle as its link. A vertex of degree three has a
separating triangle as its link, since the vertex itself lies
on one side and, at order at least five, another vertex lies on
the other side.

\emph{A separating four-cycle exists.}
Choose one with as few vertices as possible on its open side
away from the designated face. It is induced. A chord in either
of its two disks would split that disk into two triangular
regions. Each region has a vertex on the other side of its
boundary, in the opposite disk of the four-cycle. Hence each
region must be a face. This contradicts separation. Save
the disk away from the designated face and replace it by two
faces along either diagonal. Neither diagonal was present, so
the replacement leaves a simple triangulation with the same
designated face.

The saved disk is induced on its vertex set in the sphere.
Its strict vertices keep their full stars and its rim has no
chord. A three-cycle in the disk bounds a face in the disk. If
it bounded a face outside, its three vertices would all be on
the chordless rim. If the disk contained another induced
four-cycle, that cycle would also be induced in the sphere.
Each of its open sides must contain a vertex, since a triangulated
quadrangle without a strict vertex needs a diagonal. The side
away from the designated face lies within the saved disk and
has fewer strict vertices than the disk, since at least one
strict vertex of the disk lies on the new cycle. This contradicts
minimality. A strict vertex of degree four would have the rim
as its link, so its incident faces would fill the disk and give
the four-wheel. Otherwise the disk is primitive, since degree
three was already excluded.

\emph{There is no separating four-cycle.}
Choose an edge $ij$ on the designated face $ijk$ and let $ijl$
be its other incident face. An edge $kl$ would yield a tetrahedral
subgraph. At order at least five, some other vertex would lie
in one of the four triangular regions of this subgraph, making
its boundary a separating triangle. Thus $kl$ is absent.
Removing the interiors of $ijk,ijl$ and the open edge $ij$
leaves a disk with rim $i,l,j,k$. All vertices remain, so the
disk has a strict vertex. The rim is induced, and any triangle
in the disk is a face, since both removed faces used $ij$.

An induced four-cycle in the sphere would be separating, so
any induced four-cycle of the disk must have had the deleted
edge $ij$ as a chord. The other two vertices must then be common
neighbors of $i,j$. Every such neighbor forms a face on $ij$, so
the only possibilities are $k,l$. This gives just the rim.
The strict vertices keep their sphere degrees. Degrees three
and four are excluded by the link tests above, because the
sphere has neither a separating triangle nor an induced
four-cycle. The disk is therefore primitive.
\end{proof}

\begin{lemma}[A paid pentagonal rim]\label{lem:paid-pentagonal-rim}
Let a primitive disk have rim $A,C,B,D$, with its four corners
placed in order on the boundary of two positive paid triangles
on opposite sides of the temporary diagonal $AB$. The triangles
are empty cells of the current subdivision and their orientation
agrees with that of the disk. All strict target vertices are
unplaced, and the old placements are rational and satisfy
\textup{(R)}, \textup{(G)} and \textup{(L)}.

Inside this attachment we can draw some of the prescribed faces
and leave a target disk with an induced pentagonal rim. Capping
that rim with a new vertex gives a $5$-connected sphere
triangulation. The unfilled geometric region consists of five
positive paid triangles at an auxiliary point $O$ in its strict
interior. Write $A,F,C,B,D$ for the five successive rim slots,
regardless of which target label occupies each slot. Evaluated
at the current positions, the four sums
\begin{equation}\label{eq:opening}
 \begin{aligned}
    S_D&=\angle OAD+\angle OBD, &
    S_A&=\angle OFA+\angle ODA,\\
    S_F&=\angle OAF+\angle OCF, &
    S_*&=\angle FCO+\angle ADO .
 \end{aligned}
\end{equation}
are below $\pi$. Among the vertices of the remaining target
disk, only the rim is placed. The old positions and the
relative exclusions are preserved.
\end{lemma}

\begin{proof}
\emph{Opening the target rim.}
The support $F$ of $AC$ is strict
because any other rim vertex would give a chord. If $F$ saw
$B$, the cycle $A,F,B,D$ would force $FD$, as $AB$ is absent
in the target disk. Conversely, if $F$ saw $D$, the cycle
$C,F,D,B$ would force $FB$, since $CD$ is absent. If both edges
existed, the four triangles through $F$ and consecutive rim
vertices would be faces. These faces would close the link of
$F$ at degree four, contradicting its strict degree.

Remove the open face $ACF$ and the open edge $AC$. The path
$A,F,C$ cuts off that face from the original disk. The new rim
$A,F,C,B,D$ is induced by the contact check and because $AC$
was removed. A surviving three-cycle still bounds a face. A
newly induced four-cycle would have had $AC$ as a chord, with
two other vertices adjacent to both $A$ and $C$. Each such
vertex gives a face on $AC$, whose sole incident face in the
original disk was $ACF$. Thus there is no induced four-cycle
in the remaining disk. Its strict vertices retain their stars,
and $F$ keeps its original degree of at least five.

\emph{Sliding the rim.}
Maintain an induced pentagonal rim, only facial triangles, no
induced four-cycle, strict degrees at least five, and at least
one rim vertex of degree at least four. Every rim vertex has
degree at least three, since its two rim neighbors alone would
need to be joined across the disk to give its incident face,
forming a chord. At a rim vertex $x$ of degree three, write the
rim in order as $x,L,a,b,R$, and let $v$ be the unique strict
neighbor of $x$. Its faces at $x$ give the edges $Lv,Rv$.
If $v$ saw $a$, then the four-cycle $v,a,b,R$ would force $vb$,
since $aR$ is absent. The reflected argument gives the converse.
Both contacts would give all five facial rim triangles at $v$,
filling the disk as a wheel with every rim degree equal to three.
This contradicts the invariant.

The two faces at $x$ form a disk bounded by $L,x,R,v$. Their
removal replaces $L,x,R$ on the rim by $L,v,R$. We call this
operation a \emph{slide}. The rim stays induced by the contact
check just made. The graph on the surviving vertices changes by
vertex deletion, so each remaining three-cycle is still facial
and there is no new induced four-cycle. The new rim vertex $v$
loses only its neighbor $x$ and has degree at least four. All
remaining strict vertices keep their full stars. Each slide
removes one vertex of the disk, so the process terminates. A
triangulated pentagon with no strict vertex would require a rim
chord. The final disk therefore has a strict vertex, and all
its rim degrees are at least four.

\emph{The auxiliary sphere.}
Cone the final rim from a formal vertex $o$ on its outside.
The induced rim ensures that every triangle through $o$ is
one of the new faces, so all triangles in the sphere are
facial. An induced four-cycle through $o$ would require a
strict vertex $w$ adjacent to two nonconsecutive rim vertices
$i,j$. Choose the intermediate rim vertex $h$ on their
two-edge rim path. The cycle $i,h,j,w$ in the disk forces
$hw$, since $ij$ is absent and the disk has no induced
four-cycle. Now both $ihw$ and $hjw$ are faces, so the
link of $h$ in the disk is exactly $i,w,j$. This gives rim
degree three, a contradiction. Thus the capped sphere
has no induced four-cycle.

The capped sphere has at least seven vertices, so
Lemma~\ref{lem:five-connectivity} gives $5$-connectivity.
The formal vertex $o$ lies outside each of the target subdisks
used below.

\emph{Paid realization of the opening and slides.}
As in the diagonal problem of Part~I~\cite[Theorem~A]{PartI},
the point on $AB$ must pay all four corners. Here the segment
rule of Lemma~\ref{lem:placements} lets us choose an auxiliary
point $O$ in the open paid segment $AB$ arbitrarily close to
$A$, paying $C,D$ because both are off the supporting line.
Replace $AB$ by $AO,OB$ and split the two attachment triangles
along $OC,OD$. The planar rule of the same lemma places $F$
strictly inside $AOC$ near the midpoint of $OC$, paying $A,O,C$.
Retain the face $ACF$. The other five triangles are positive
paid cells with interiors disjoint, in cyclic order around
$O$ (Figure~\ref{fig:opening-slide}, left). This construction
also allows a straight boundary angle at either end of $AB$,
since it uses the two triangle interiors separately.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[scale=.91,line join=round,line cap=round]
\begin{scope}
\coordinate (A) at (0,0);
\coordinate (B) at (3.92,0);
\coordinate (C) at (1.40,2.35);
\coordinate (D) at (2.56,-1.11);
\coordinate (O) at (1.40,0);
\coordinate (F) at (1.23,1.02);
\fill[MidnightBlue!8] (A)--(F)--(C)--(B)--(D)--cycle;
\path[finished region] (A)--(C)--(F)--cycle;
\draw[ink,thick] (A)--(C)--(B)--(D)--cycle;
\draw[ink,thin] (A)--(O)--(B) (C)--(O)--(D) (O)--(F);
\draw[MidnightBlue,very thick] (A)--(F)--(C);
\vertex{A}{left}\vertex{B}{right}\vertex{C}{above}
\vertex{D}{below right}\vertex{O}{below left}\vertex{F}{above left}
\node[font=\small,ink] at (1.95,-1.62) {Opening the quadrangular rim};
\end{scope}
\begin{scope}[xshift=5.17cm]
\coordinate (O) at (1.92,-.93);
\coordinate (L) at (.10,.72);
\coordinate (x) at (1.92,2.30);
\coordinate (R) at (3.74,.92);
\coordinate (v) at (1.92,1.39);
\fill[MidnightBlue!8] (O)--(L)--(v)--(R)--cycle;
\path[finished region] (L)--(x)--(R)--(v)--cycle;
\draw[ink,thick] (O)--(L)--(x)--(R)--cycle;
\draw[ink,thin] (O)--(v)--(x);
\draw[MidnightBlue,very thick] (L)--(v)--(R);
\vertex{O}{below}\vertex{L}{left}\vertex{x}{above}
\vertex{R}{right}\vertex{v}{above right}
\node[font=\small,ink] at (1.92,-1.62) {One slide at $x$};
\end{scope}
\end{tikzpicture}
\caption{Creating the paid pentagonal rim. The left panel shows
$O$ on $AB$ and $F$ inside $AOC$. Keeping the hatched face $ACF$
replaces $AC$ on the remaining rim by $A,F,C$. The right panel
shows a slide with $v$ on $Ox$, paying $L,R$. The hatched faces
$Lxv,vxR$ are complete. The rim interval becomes $L,v,R$, and
$OLv,OvR$ are the two affected triangles of the fan at $O$.}
\label{fig:opening-slide}
\end{figure}

The first three sums in \eqref{eq:opening} are the opposite
angle sums on the spokes $OD,OA,OF$. The fourth will be the
sum of two receiver charges. To verify the bounds at the opening,
first note that $S_D=\angle BAD+\angle ABD<\pi$ for every
$O$ in the open segment $AB$. For each such $O$ use the reference
$F_0=(O+C)/2$. As $O$ tends to $A$ along $AB$, the rays
$F_0O$ and $F_0A$ have the same limit, and the ray $AF_0$ tends
to $AC$. At the reference, $\angle OCF_0=\angle F_0CO=0$.
Also $\angle ODA=\angle ADO$ tends to zero. Consequently
$(S_A,S_F,S_*)$ tends to $(0,\angle BAC,0)$, whose entries are
all below $\pi$. Choose the actual paid $O$ sufficiently close
to $A$ to obtain the strict bounds at $F_0$. With this $O$
fixed, continuity gives a nonempty open set inside $AOC$ near
$F_0$ with the same bounds. Use this set for the planar choice
of $F$.

Execute the combinatorial slides in order. In a slide at $x$,
the positive fan triangles $OLx,OxR$ put $L,R$ off the line
$Ox$ (Figure~\ref{fig:opening-slide}, right). Apply the
segment rule to place $v$ on the open paid segment $Ox$ near
$x$, paying $L,R$. This cuts $OLx$ into $OLv$ and $Lxv$,
and $OxR$ into $OvR$ and $vxR$. Retain $Lxv,vxR$ as the
finished faces. The two new fan triangles are positive and
retain the sectors at $O$ of the triangles they replace. In
\eqref{eq:opening} only the slot formerly occupied by $x$
changes. The four sums are continuous as the new position
tends to $x$, since each angle is in a positive fan triangle
at the limit. Each slide can therefore be made close enough to
$x$ to preserve the four strict inequalities. The five sectors
still surround $O$, which remains strictly interior. Each choice
preserves the exclusions with respect to all placed labels.
\end{proof}

\begin{samepage}
\begin{lemma}[Filling the pentagonal disk]\label{lem:fill-pentagon}
Suppose the remaining target disk and its five geometric triangles
satisfy the conclusions of Lemma~\ref{lem:paid-pentagonal-rim}.
The disk has a paid drawing realizing its prescribed faces within
that region, fixing the rim and all other old positions
and preserving the relative exclusions.
\end{lemma}
\end{samepage}

\begin{proof}
Use $Y,P_0,X,Z,Q_0$ for the final slots $A,F,C,B,D$,
respectively. The face on the interior side of $XZ$ has a
strict third vertex $W$, since the rim is induced. The only
target labels already placed in the disk are on the rim, so
$W$ is unplaced. Assign $W$ to the auxiliary position $O$.
This renames the label at that position and preserves all
exclusions. Retain the paid face $XZW$. Figure~\ref{fig:entrance-guide}
shows the roles of the other four triangles.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=.89cm,line cap=round,line join=round]
\coordinate (W) at (0,0);
\coordinate (Y) at (-1.8,-.8);
\coordinate (P) at (-1.1,1.05);
\coordinate (X) at (.7,1.45);
\coordinate (Z) at (1.75,.14);
\coordinate (Q) at (1.13,-1.57);
\path[active region] (P)--(Y)--(W)--cycle (Z)--(Q)--(W)--cycle;
\path[receiver region] (P)--(X)--(W)--cycle (Y)--(Q)--(W)--cycle;
\path[finished region] (X)--(Z)--(W)--cycle;
\draw[ink,thick] (Y)--(P)--(X)--(Z)--(Q)--cycle;
\draw[ink,thick] (W)--(Y) (W)--(P) (W)--(X) (W)--(Z) (W)--(Q);
\vertex{W}{above left}\vertex{Y}{left}\vertex[P_0]{P}{above left}
\vertex{X}{above right}\vertex{Z}{right}\vertex[Q_0]{Q}{below right}
\node[ink,anchor=west,font=\small] at (2.63,.59) {active task};
\node[ink,anchor=west,font=\small] at (2.63,.08) {receiver};
\node[ink,anchor=west,font=\small] at (2.63,-.43) {retained face};
\path[active region] (2.32,.47) rectangle (2.56,.71);
\path[receiver region] (2.32,-.04) rectangle (2.56,.20);
\path[finished region] (2.32,-.55) rectangle (2.56,-.31);
\end{tikzpicture}
\caption{The five triangles at the end of the slides. The two
active triangles are $P_0YW$ and $ZQ_0W$. They use different sides
of the receiver $YWQ_0$, and $P_0YW$ also uses the receiver $P_0XW$.
The face $XZW$ is already complete.}
\label{fig:entrance-guide}
\end{figure}

In the capped sphere, the cyclic link of $X$ has order
$P_0,\ldots,W,Z,o$ up to reversal. Let $H$ be the path from
$W$ back to $P_0$ omitting $Z,o$. It has at least two edges
because $X$ has at least five neighbors. Since every triangle
through $X$ is facial, only consecutive neighbors in the cyclic
link can be adjacent, and $H$ is induced. In the target
pentagonal disk, the full link from $P_0$ through $W$ to $Z$
meets the rim only at its endpoints, since the rim is induced.
This link cuts off the disk fan at $X$. The remaining disk
has boundary $H$ followed by $Y,Q_0,Z$ and then the edge $ZW$.

Apply Lemma~\ref{lem:partition} in that disk, with common
start $W$ and prescribed paths
\[
                 D=(W,Z,Q_0),\qquad E=(H,Y),
                 \qquad de=Q_0Y ,
\]
where $(H,Y)$ appends the edge $P_0Y$ to $H$. The two paths
meet only at $W$ and have at least two edges each.

For $h$ on $H$ other than $W$, the edge $hZ$ is absent because the only
faces on $XZ$ in the capped sphere are $XZW$ and $XZo$. The
edge $hQ_0$ is also absent. It would give the induced four-cycle
$h,X,Z,Q_0$ with missing chords $hZ,XQ_0$. The induced rim
excludes $YZ$, so $Q_0Y$ is the only edge joining the exclusive
parts of the prescribed paths. The sole internal mark of $D$
is $Z$, and the internal marks of $E$ are the vertices of $H$
other than $W$. A strict vertex $k$ in the remaining disk cannot
see both $Z$ and such a mark $h$. The cycle $h,X,Z,k$ would be
induced, since $hZ$ is absent and the full star of $k$ lies in
the disk with $X$ removed. This verifies the disjoint-protection
hypothesis of Lemma~\ref{lem:partition}.

Table~\ref{tab:pentagonal-tasks} specifies the two tasks.
The free paths are induced by Lemma~\ref{lem:partition}.
The reverse of $H$ is induced and supported by $X$, which is
outside the first child. Lemma~\ref{lem:clean} therefore makes
it clean throughout that child, so its restriction to each
crossing cell and to the required terminal interval is clean.

\begin{table}[!htbp]
\centering
\small
\caption{Tasks inside the pentagonal rim. The reverse of $H$ is
the controlled path in $P_0YW$. The other task is one-sided.}
\label{tab:pentagonal-tasks}
\begin{tabularx}{\linewidth}{@{}llX@{}}
\toprule
\textbf{Triangle} & \textbf{Retained sides} & \textbf{Paths and receivers}\\
\midrule
$P_0YW$ & $P_0Y$ &
Reverse of $H$ on $P_0W$ of $P_0XW$. Free path $Y\ldots W$
on $YW$ of $YQ_0W$.\\
$ZQ_0W$ & $ZQ_0,ZW$ &
Free path $Q_0\ldots W$ on $Q_0W$ of $YQ_0W$.\\
\bottomrule
\end{tabularx}
\end{table}

\Needspace{10\baselineskip}
\paragraph{Handoff from the pentagonal fan.}
\emph{Placed labels.} The target disks meet only at $W$.
The first contains the placed corners $P_0,Y,W$ and the second
contains $Z,Q_0,W$. Their boundary orders agree with the
cyclic orders of the respective placed corners. The cap vertex
$o$ lies outside both disks.

\emph{Receiver arcs.} Each receiving triangle lies opposite
its active triangle across the assigned side. The arcs across
$YW$ and $Q_0W$ in the common receiver $YQ_0W$ have disjoint
interiors and a common endpoint $W$. The arc across $P_0W$
belongs to the separate receiver $P_0XW$.

\emph{Reserves and control.} When both free paths develop,
the three side tests and the first task's total charge test are
\[
\begin{aligned}
  \angle P_0YW+\angle P_0XW &= S_F<\pi,\\
  \angle YP_0W+\angle YQ_0W &= S_A<\pi,\\
  \angle Q_0ZW+\angle Q_0YW &= S_D<\pi,\\
  \angle P_0XW+\angle YQ_0W &= S_*<\pi.
\end{aligned}
\]
The first two tests concern $P_0W,YW$ in $P_0YW$. The third
concerns $Q_0W$ in $ZQ_0W$. The latter task has just one
possible charge, $\angle Q_0YW<\pi$. Each retained side has
zero charge and positive slack. A free path of one edge is
retained, which only decreases the charges. The clean $X$-link
supplies the control in the first task, and the second task
uses the one-sided conclusion of Theorem~\ref{th:extension}.

\emph{Joining.} Run the first task and then the second.
After the first return, the common receiver remains a single
cyclic cell. Its side $Q_0W$, its charge on that side, and the
reserved arc for the second task are unchanged. The second
task therefore has the same geometric input on $Q_0W$ and
still has only its three corners placed. Use the complete
trace of the $X$-link to fill the receiver $P_0XW$ by joining
$X$ to the vertices of that trace. After both returns, the
boundary of the common cyclic cell consists of the two free
traces and $YQ_0$, in the order prescribed by
Lemma~\ref{lem:partition}. The prescribed middle triangulation
can be drawn there using paid chords, since its diagonals
have no alternating endpoints in that cyclic order. The two
returned disks, these two filled cells, and $XZW$ realize
all faces of the target pentagonal disk. They preserve every
rim edge and all old positions.
\end{proof}

\begin{samepage}
\begin{lemma}[A prescribed triangular exterior]\label{lem:global}
Let a simple sphere triangulation have a designated exterior
face. Prescribe its three vertices in the corresponding cyclic
order at the corners of an empty positive paid triangular cell
of a finite straight-line subdivision. The other target vertices
are unplaced. Assume all placed labels are rational and satisfy
\textup{(R)}, \textup{(G)} and \textup{(L)}.

Then the disk obtained by omitting the exterior face has a
straight-line drawing in the given triangle, realizing its
prescribed oriented faces with paid edges. The drawing fixes
the boundary and all old positions and preserves the exclusions
relative to all placed labels.
\end{lemma}
\end{samepage}

\begin{proof}
Induct on the number of target vertices. With three vertices
the disk is a single face and the given triangle is its drawing.
With four vertices the triangulation is a tetrahedron. The
planar rule of Lemma~\ref{lem:placements} puts the fourth
vertex strictly inside the triangle, paying all three corners.

\emph{A separating triangle.} Save the disk on the side away
from the designated face and replace it by a triangular face.
Draw the smaller sphere triangulation by induction, with the
same designated face as before. Then cap the saved disk by one
face on its boundary, designate that face as its exterior, and
apply induction inside the paid triangle drawn for the
replacement face. Only the three corners of the saved disk
are placed at the start of this second call. Each call omits
the vertices on one open side of the separating triangle, so
both orders decrease. The two drawings join along their fixed
triangle, and the second call preserves the exclusions relative
to the entire first drawing.

\emph{A separating four-cycle and no separating triangle.}
Apply Lemma~\ref{lem:quadrangular-reduction} and draw the
smaller triangulation by induction. The two empty paid
triangles incident with the added diagonal form the attachment
for the saved disk. The four rim corners are the only placed
labels of that disk. If it is a four-wheel, use the segment
rule of Lemma~\ref{lem:placements} to put its hub on the open
diagonal, paying the two corners off the line. The two
attachment triangles then split into the four prescribed
faces at the hub. The two pieces of the old diagonal are hub
edges and the old diagonal is removed. Otherwise the saved
disk is primitive.

\emph{No separating triangle or four-cycle.}
Use $ijk,ijl$ from Lemma~\ref{lem:quadrangular-reduction}.
Place $l$ strictly inside $ijk$ by the planar rule, paying
$i,j,k$. Retain $ijl$. The other two cells $ikl,jkl$ are empty
positive paid triangles on opposite sides of $kl$, with rim
$i,l,j,k$. Thus they give the attachment for the primitive
disk from the lemma, with only its rim placed.

In the two primitive cases, Lemma~\ref{lem:paid-pentagonal-rim}
draws the opening and slide faces and prepares a paid pentagonal
rim. Lemma~\ref{lem:fill-pentagon} fills the remaining region.
The drawing realizes the prescribed faces within the attachment
and agrees with the surrounding drawing along its fixed boundary.
In every case the old positions and the exclusions are preserved.
\end{proof}

\Needspace{13\baselineskip}
\begin{proof}[Proof of Theorem~\ref{th:main}]
For graphs on at most two vertices, take the required number of
points from $(0,0),(1,0)$. For a larger graph, augment to a
sphere triangulation as above. Choose an exterior face and put
its vertices in order at $(0,0),(6,0),(3,4)$. Its side lengths
are $6,5,5$. The dot products of the two incident side vectors
at its corners are $18,18,7$, so condition~\textup{(R)} holds.
The three corners are noncollinear, so none is the midpoint of
the other two. The remaining tests in \textup{(G)} and
\textup{(L)} require four distinct labels. Lemma~\ref{lem:global}
therefore gives a drawing with rational positions and paid edges.

Delete the augmentation edges. Let $N$ be a positive integer
divisible by the denominators of both coordinates of every vertex
and of every remaining edge length. The dilation $x\mapsto Nx$
gives integer coordinates and lengths, preserving all incidences
and the absence of crossings~\cite[Lemma~1.4]{PartI}.
\end{proof}

\begingroup\raggedright

\endgroup

\begin{thebibliography}{99}

\bibitem{Almering}
J.~H.~J. Almering, \emph{Rational quadrilaterals},
Indag. Math. \textbf{25} (1963), 192--199.
\href{https://doi.org/10.1016/S1385-7258(63)50020-1}{doi:10.1016/S1385-7258(63)50020-1}.

\bibitem{ABT}
K. Ascher, L. Braune, and A. Turchet,
\emph{The Erd\H{o}s--Ulam problem, Lang's conjecture, and uniformity},
Bull. Lond. Math. Soc. \textbf{52} (2020), 1053--1063.
\href{https://doi.org/10.1112/blms.12381}{doi:10.1112/blms.12381}.

\bibitem{Benediktovich}
V.~I. Benediktovich, \emph{On rational approximation of a geometric graph},
Discrete Math. \textbf{313} (2013), 2061--2064.
\href{https://doi.org/10.1016/j.disc.2013.06.018}{doi:10.1016/j.disc.2013.06.018}.

\bibitem{BerrySquare}
T.~G. Berry, \emph{Points at rational distance from the corners of a unit square},
Ann. Scuola Norm. Sup. Pisa Cl. Sci. (4) \textbf{17} (1990), 505--529.
\url{https://www.numdam.org/item/ASNSP_1990_4_17_4_505_0/}.

\bibitem{Berry}
T.~G. Berry,
\emph{Points at rational distance from the vertices of a triangle},
Acta Arith. \textbf{62} (1992), 391--398.
\href{https://doi.org/10.4064/aa-62-4-391-398}{doi:10.4064/aa-62-4-391-398}.

\bibitem{Biedl}
T. Biedl, \emph{Drawing some planar graphs with integer edge-lengths},
Proc. 23rd Canad. Conf. Comput. Geom. (CCCG 2011), 291--296.
\url{https://2011.cccg.ca/PDFschedule/papers/paper36.pdf}.

\bibitem{BS}
A.~I. Bobenko and B.~A. Springborn,
\emph{A discrete Laplace--Beltrami operator for simplicial surfaces},
Discrete Comput. Geom. \textbf{38} (2007), 740--756.
\href{https://doi.org/10.1007/s00454-007-9006-1}{doi:10.1007/s00454-007-9006-1}.

\bibitem{BFKMZ}
A. B\"ungener, H. F\"orster, S. Kobourov, J. Miller, and J. Zink,
\emph{Embedding trees and cactus graphs with integer edge lengths on a compact integer grid},
preprint, 2026.
\href{https://arxiv.org/abs/2509.04168v2}{arXiv:2509.04168v2}.

\bibitem{BHM}
A.~P. Burger, H. Harborth, and M. M\"oller,
\emph{Plane integral drawings of the platonic solid graphs with triangle faces},
Discrete Math. Lett. \textbf{6} (2021), 60--67.
\href{https://doi.org/10.47443/dml.2021.s108}{doi:10.47443/dml.2021.s108}.

\bibitem{CS}
D.~J. Chang and T. Sun,
\emph{Harborth's conjecture for 4-regular planar graphs},
32nd International Symposium on Graph Drawing and Network Visualization,
LIPIcs \textbf{320} (2024), 38:1--38:9.
\href{https://doi.org/10.4230/LIPIcs.GD.2024.38}{doi:10.4230/LIPIcs.GD.2024.38}.

\bibitem{CTZ}
P. Corvaja, A. Turchet, and U. Zannier,
\emph{Rational distances from given rational points in the plane},
Geom. Dedicata \textbf{219} (2025), article~59.
\href{https://doi.org/10.1007/s10711-025-01019-0}{doi:10.1007/s10711-025-01019-0}.

\bibitem{Dubickas}
A. Dubickas, \emph{On some rational triangles},
Mediterr. J. Math. \textbf{9} (2012), 95--103.
\href{https://doi.org/10.1007/s00009-011-0112-1}{doi:10.1007/s00009-011-0112-1}.

\bibitem{Fary}
I. F\'ary, \emph{On straight line representation of planar graphs},
Acta Sci. Math. (Szeged) \textbf{11} (1948), 229--233.
\url{https://acta.bibl.u-szeged.hu/13574/}.

\bibitem{FPP}
H. de Fraysseix, J. Pach, and R. Pollack,
\emph{How to draw a planar graph on a grid},
Combinatorica \textbf{10} (1990), 41--51.
\href{https://doi.org/10.1007/BF02122694}{doi:10.1007/BF02122694}.

\bibitem{GGM}
J. Geelen, A. Guo, and D. McKinnon,
\emph{Straight line embeddings of cubic planar graphs with integer edge lengths},
J. Graph Theory \textbf{58} (2008), 270--274.
\href{https://doi.org/10.1002/jgt.20304}{doi:10.1002/jgt.20304}.

\bibitem{HKMS}
H. Harborth, A. Kemnitz, M. M\"oller, and A. S\"ussenbach,
\emph{Ganzzahlige planare Darstellungen der platonischen K\"orper},
Elem. Math. \textbf{42} (1987), 118--122.
\href{https://doi.org/10.5169/seals-40039}{doi:10.5169/seals-40039}.

\bibitem{KH}
A. Kemnitz and H. Harborth,
\emph{Plane integral drawings of planar graphs},
Discrete Math. \textbf{236} (2001), 191--195.
\href{https://doi.org/10.1016/S0012-365X(00)00442-8}{doi:10.1016/S0012-365X(00)00442-8}.

\bibitem{PartI}
S. Kintali, \emph{On the Harborth conjecture. Part I. Quadrilaterals},
preprint, 2026.
\href{https://arxiv.org/abs/2607.02535v3}{arXiv:2607.02535v3}.

\bibitem{Kleber}
M. Kleber,
\emph{Encounter at far point},
Math. Intelligencer \textbf{30} (2008), no.~1, 50--53.
\href{https://doi.org/10.1007/BF02985756}{doi:10.1007/BF02985756}.

\bibitem{Love}
J. Love,
\emph{Rational configuration problems and a family of curves},
J. Number Theory \textbf{269} (2025), 370--396.
\href{https://doi.org/10.1016/j.jnt.2024.09.008}{doi:10.1016/j.jnt.2024.09.008}.

\bibitem{MNR}
T. Mchedlidze, M. N\"ollenburg, and I. Rutter,
\emph{Drawing planar graphs with a prescribed inner face},
Graph Drawing (GD 2013), Lecture Notes in Comput. Sci. \textbf{8242},
Springer, 2013, 316--327.
\href{https://doi.org/10.1007/978-3-319-03841-4_28}{doi:10.1007/978-3-319-03841-4\_28}.

\bibitem{Schnyder}
W. Schnyder, \emph{Embedding planar graphs on the grid},
Proc. 1st ACM--SIAM Sympos. Discrete Algorithms (SODA 1990), 138--148.
\href{https://doi.org/10.5555/320176.320191}{doi:10.5555/320176.320191}.

\bibitem{SDZ}
J. Solymosi and F. de Zeeuw, \emph{On a question of Erd\H{o}s and Ulam},
Discrete Comput. Geom. \textbf{43} (2010), 393--401.
\href{https://doi.org/10.1007/s00454-009-9179-x}{doi:10.1007/s00454-009-9179-x}.

\bibitem{SunRigidity}
T. Sun, \emph{Rigidity-theoretic constructions of integral Fary embeddings},
Proc. 23rd Canad. Conf. Comput. Geom. (CCCG 2011), 287--290.
\url{https://2011.cccg.ca/PDFschedule/papers/paper20.pdf}.

\bibitem{SunQuartic}
T. Sun, \emph{Drawing some 4-regular planar graphs with integer edge lengths},
Proc. 25th Canad. Conf. Comput. Geom. (CCCG 2013), 193--198.
\url{https://cccg.ca/proceedings/2013/papers/paper_47.pdf}.

\bibitem{Tutte}
W.~T. Tutte, \emph{How to draw a graph},
Proc. London Math. Soc. (3) \textbf{13} (1963), 743--767.
\href{https://doi.org/10.1112/plms/s3-13.1.743}{doi:10.1112/plms/s3-13.1.743}.

\end{thebibliography}
\end{document}